\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.93]{helvet}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=1in,top=0.94in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{15515A}
\definecolor{muted}{HTML}{42545D}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdfauthor={Joshua Wicoff},pdfsubject={Open Inquiry, preprint v1.0, 28 December 2026},
pdftitle={The sharp order for congruent polygonal Venn diagrams}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\sect}[1]{\par\addvspace{9pt}{\large\sffamily\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\subh}[1]{\par\addvspace{6pt}{\sffamily\bfseries\color{ink}#1\par}\nobreak}

\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{12}{12}{9}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{20}{20}{12}{9}
\newcommand{\ord}{2^n/n^{3/2}}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{The sharp order for congruent polygonal Venn diagrams}{title}
{\sffamily\bfseries\fontsize{20}{23}\selectfont\color{ink}The sharp order for congruent\\polygonal Venn diagrams\par}
\vspace{3pt}
{\sffamily\textbf{Joshua Wicoff}\quad Independent Researcher\quad
\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par}
{\color{ink}\rule{\linewidth}{0.65pt}}\par
\textbf{Abstract.} How many sides must a single convex polygon have for $n$ rotated and translated copies to form a simple Venn diagram? We prove that the minimum has order $\ord$. This closes the factor of order $n$ between the previous lower and upper bounds in [1]. The key is to store one row of a drawing at a time on the polygon. As copies move through successive intervals, each stored row serves many drawings. We complete the two partial ends of the sequence while preserving every required region. We also give bounds on the normalized count and show that rational coordinates of linear bit length suffice.

\subh{Theorem}

Let $K(n)$ be the least number of maximal sides on one convex polygon whose $n$ directly congruent copies form a simple Venn diagram. Every strict membership set, including the exterior, must be nonempty and connected. All inter-copy contacts must be transverse crossings of two open sides, without triples. Put $A_{n} = n^{3/2}K(n)/2^{n}$ and $C_{0} = \sqrt{28/(3\pi )}$. Then

\[
K(n)=\Theta\!\left(2^n/n^{3/2}\right),\qquad
0.42344<\liminf_{n\to\infty} A_n
\le\limsup_{n\to\infty}A_n
\le 4\sqrt{\frac{28}{3\pi}} .
\]

The upper expression is approximately $6.894510594435$. Whether $A_{n}$ converges and the best constants remain open here. For these constructions the explicit rational vertices, direct motions and strict witnesses can use $O(n)$ bits per numerator and denominator.

\textbf{Standalone result.} Sections 1--8 alone give the same sharp order with the uncommuted paths and real motions. Their outside bounds are $(2\Phi (z)-1)/z - 4\phi (z)$ for any fixed $z > 0$ and $8C_{0}$, where $\Phi$ and $\phi$ are the standard normal distribution function and density. At $z = 2.62$ these are about $0.32675$ and $13.78902$. The stronger lower bound, reordering and rational precision are separate refinements. The order argument uses none of them.

\subh{Requirements}

A polygon is a closed convex body with nonempty interior and finitely many maximal straight sides. For every subset $S$ of the $n$ names, the open set

\[
U_S=\bigcap_{i\in S}\operatorname{int}K_i
\ \cap\!
\bigcap_{i\notin S}(\mathbb R^2\setminus K_i)
\]

must be nonempty and connected. This includes the unbounded region. Every contact between different boundaries must be a transverse crossing in the relative interiors of two sides. Triple contacts are forbidden. Direct congruence permits rotations and translations of one master polygon. The shape may depend on $n$.

\subh{The saving}

In the earlier side-count paper [1], a path on $m$ labels visits all subsets at a total drawing cost of $O(2^{m}/\sqrt{m})$ linear pieces. Storing every row of every call on the master costs a factor of order $n$ more than the general lower bound. We store one row in each successive short interval. A rotation makes label $i$ read interval $t-i$ at time $t$. Thus a single stored row serves $m$ calls, each time on a different copy.

The ends are the difficulty. When a row first becomes visible, some other rows of its drawing are missing. Discarding those rows can repeat a prefix. We supply the missing rows on temporary labels, then extend each finite end to a complete path. A small quadratic translation separates the unwanted occurrences of the two exceptional drawings. These steps let $m/n$ tend to $1/2$.

\textbf{Reading guide.} The growth proof runs from \S{}1 to \S{}8. Readers interested only in that proof can skip \S{}1.1, the reordering in \S{}4.4, the summary of choices in \S{}7.5, \S{}8.1 and the appendices. The rule that every occurrence in a half uses the same profiles applies throughout.

\pdfbookmark[1]{1. A lower bound from a band of ranks}{sec15}
\sect{1. A lower bound from a band of ranks}

This section gives the argument of [1, \S{}2] with an asymptotic choice of the band. It applies to different shapes as well. Write $B$ for the total number of sides.

Choose $O$ in the common interior off all lines through two distinct corners or crossings, including mixed pairs. Each ray has a unique exit radius for each polygon. These are continuous in direction, for instance by the side inequalities. Order the names by decreasing radius. Every proper crossing swaps adjacent names. The two supporting lines miss $O$ and have different directions. Corners change the active side. The choice of $O$ separates the bearings of all these events.

Let $x_{j}$ count exchanges of positions $j$ and $j+1$, with $x_{0} = x_{n} = 0$. For $0 < j < n$ a set $S$ of size $j$ is witnessed at exactly the directions for which the smallest radius in $S$ exceeds the largest outside $S$. These directions form an open set. They are the continuous radial image of the connected region $U(S)$, which avoids $O$. Some other set of that size occurs, so this image is one proper nonempty open arc.

At this rank these disjoint arcs cover the circle minus precisely the ties between positions $j$ and $j+1$. Each such tie changes the prefix. Counting components gives

\[
 x_j=\binom nj\quad(1\le j<n),\qquad
 \sum_{j=1}^{n-1}x_j=2^n-2 .
\]

\subh{Charging straight sides}

Keep the positions $a$ through $b$, where $1 \le a < b \le n$. A straight side starts an interval of activity on entering this band or on replacing a side at a corner inside it. Reentry starts another interval. Over one turn there are at most $B+x_{a-1}+x_{b}$ starts. Internal exchanges do not start new intervals.

At an internal exchange charge the side with the later current start, looking backward from the exchange. Each straight side subtends less than a half-turn at $O$, so this is well defined even across a cut of the circle. Lift a fixed interval forward from its own start. Every older partner charged to it was one of the $b-a$ other sides active immediately after that start. Each can cross the segment only once. Consequently

\[
 B\ \ge\ \frac{1}{b-a}\sum_{j=a}^{b-1}\binom nj-x_{a-1}-x_b. \tag{1}
\]

Take $a-1$ and $b$ nearest to $n/2-z\sqrt{n}/2$ and $n/2+z\sqrt{n}/2$. The width is asymptotic to $z\sqrt{n}$. By the $binomial$ central limit theorem the sum divided by $2^{n}$ tends to $2\Phi (z)-1$. By Stirling's formula each boundary term divided by $2^{n}/\sqrt{n}$ tends to $2\phi (z)$. For congruent polygons $B = nK$ where $K$ is the side count of each. This proves the lower estimate.

\subh{1.1. Corners charged by rank}

Retain the generic interior origin, descending radial order and exact counts $x_{j}$ from \S{}1. In particular $x_{0} = x_{n} = 0$ and $x_{j} = \binom{n}{j}$ otherwise. At each proper rank, connected strict regions project onto single open arcs, one per subset. Only ties at that rank cut those arcs. Exact counts matter because we will subtract the boundary terms.

Let $C_{r}$ count corners at position $r$ and $T_{a}$ count all corners at positions $a$ through $n$. Put $B = T_{1}$. For $1 \le a < b \le n$ write $d = b-a$. The following charge by rank gives

\[
\sum_{j=a}^{b-1} x_j
\le d(x_{a-1}+x_b)+\sum_{r=a}^{b-1}(b-r)C_r
=d(x_{a-1}+x_b+T_a)-\sum_{u=a+1}^{b}T_u . \tag{1a}
\]

\textbf{Proof.} Split each straight side into intervals of continuous activity in positions $a$ through $b$, restarting on reentry or at a new corner. At an internal swap take the side $S$ moving from farther to nearer and denote the other polygon by $J$. The radial point on $S$ enters $J$. It traverses $S$ monotonically, and $S$ meets the whole convex body $J$ in an interval. Every earlier point of this active interval was exterior to $J$. Thus $J$ lay strictly below $S$ until the swap, even through changes of $J's$ own sides.

If $J$ was in the band just after $S$ started at $r$, charge that start with the name $J$. There are at most $b-r$ such names and $S$ enters each at most once. Entry of $S$ from above has capacity $d$ and entry from below has zero capacity for this charge. Otherwise $J$ was below the band. Charge its last entry from below with $S$. This $S$ was continuously active and among the $d$ other segments at that entry. Each can enter $J$ only once. The entry has no first-case charge. These capacities give (1a), with no seam term since each side spans less than half a turn. Summing the corner weights gives the tail identity including $T_b$.

\textbf{From bands to a coefficient.} Fix $H$ independently of $n$. Set $c = \sqrt{2/\pi }$, $q(x) = \exp (-x^{2}/2)$ and $P(x) = \int _{0}^{x} q(t) dt$. Round $a_{i}-1$ and $b$ to the nearest integers to $n/2-i\sqrt{n}/(2H)$ and $n/2+v\sqrt{n}/(2H)$, respectively. Use $s_{i}$ as a lower bound for the liminf of the tail at $a_{i}$ times $\sqrt{n}/(c\cdot 2^{n})$. Set all uncomputed early terms to zero. With $x = i/H$ and $y = v/H$, any fixed positive integer $v$ at each $i$ permits

\[
s_i=\max\left\{s_{i-1},
\frac{H(P(x)+P(y))+\sum_{j<i}s_j}{i+v}-q(x)-q(y)\right\}. \tag{1b}
\]

Indeed the $binomial$ mass divided by $2^{n}$ tends to $c(P(x)+P(y))/2$, each endpoint count times $\sqrt{n}/2^{n}$ tends to $c$ times the respective $q$, and $d/\sqrt{n}$ tends to $(i+v)/(2H)$. In the tail sum each block from $a_{j+1}+1$ through $a_{j}$ contributes at least its length times the tail at $a_{j}$. Its length divided by $d$ tends to $1/(i+v)$. Discard unused nonnegative terms and take the liminf of a finite sum. Monotonicity supplies the first alternative. Thus $c s_{i}$ bounds the normalized total from below, including for differing shapes. In the congruent minimum $B = nK(n)$.

\textbf{An integer certificate.} Choose $H=131072$ and $D=2^{72}$. At index $0\le i\le 4H$ enclose $Dq(i/H)$ between integers $l_i$ and $U_i$. To do so, put $t=i^2/(2H^2\,2^{14})$. Bound $e^{-t}$ by its cubic Taylor polynomial at zero from below and its quartic polynomial from above. Both are positive on this range. Scale by $D$ and round outwards. Square the resulting interval fourteen times, dividing by $D$ and rounding outwards at each step. Since $|q''|\le1$, the composite trapezoidal error on $[0,i/H]$ is at most $i/(12H^3)$. Hence $V_i\le DP(i/H)$ for

\[
 V_i=\left\lfloor\frac{6H^2\sum_{j=1}^i(l_{j-1}+l_j)-iD}{12H^3}\right\rfloor .
\]

Use $S$ for a lower bound on $Ds_i$, and $A$ for the sum of the earlier integer bounds. Initialize $S=A=0$, $v=2H$. For $i=H,\ldots,4H$, first increase $v$ by one as long as both $v<3H$ and
\[
 (i+v)U_v\bigl(H^2+v(i+v)\bigr)>H^2\bigl(H(V_i+V_v)+A\bigr).
\]
This selects a permissible band. Its optimality is immaterial. Then set
\[
 S\gets\max\left(S,\left\lfloor\frac{H(V_i+V_v)+A}{i+v}\right\rfloor-U_i-U_v\right),
 \qquad A\gets A+S .
\]

The last increase occurs at $(i,v)=(473940,342911)$ and gives $S=2506180037506836365262$. Using $\pi<355/113$ gives $c>79788452/10^8$. Thus $cS/D>0.42344071844347825775$. The accompanying script evaluates these inequalities using integers throughout. The weaker positive bound from (1) suffices for the order theorem.

\pdfbookmark[1]{2. Extending a path without losing any prefixes}{sec40}
\sect{2. Extending a path without losing any prefixes}

Read a permutation from first to last, also called top to bottom. At a swap of adjacent positions $j$, $j+1$ only the prefix set of size $j$ changes. An open path is \textbf{complete} for a family if the prefix sets are exactly that family and each occupies one nonempty consecutive run of states. For all subsets of $r$ free names this requires $2^{r}-r-1$ swaps. The initial state supplies $r+1$ sets and each swap starts one new run.

A \textbf{drop} moves a name down through a nonempty consecutive block, by swaps in increasing ranks. A rise is the reverse operation. Each one-step exchange can be drawn as a drop. A template acts on the actual list of names received at entry.

\subh{Extension by a free name}

Given paths $P$, $Q$ on the same names with the exit of $P$ equal to the entry of $Q$, write $T_{x}(P,Q)$ for the following path. Hold the new name $x$ first during $P$, drop it to last, then run $Q$ with $x$ last. At every proper rank the drop switches the prefix once, from one containing $x$ to one omitting it. Thus if the children are complete for families $\mathcal{A}$, $\mathcal{B}$, the result is complete for

\[
 \{S\cup\{x\}:S\in\mathcal A\}\ \cup\ \mathcal B.
\]

The families may differ. Each must contain the empty and full sets of its ground set, as any family of prefixes does. The same rule works starting at the bottom and rising, with the two statuses exchanged. We often suppress $x$.

\subh{Completion lemma}

\textbf{Lemma $1$.} Let $P$ be any path on $r \ge 1$ names in which no prefix returns once lost. Add three names $x$, $h$, $z$. A complete path on all $r+3$ names can begin with $P$ in the fixed frame $x$, $h$, $P$, $z$. It can instead end with that framed path.

\textbf{Proof.} Write $U$ for the first list and $\mathcal{H}$ for the prefixes of $P$. With $x$ first and $z$ last run $T_{h}(P,P^{-1})$, using literal reversal. This ends at $x U h z$. Its proper prefixes are exactly the sets with $x$ present, $z$ absent, unrestricted $h$ and old part in $\mathcal{H}$. Drop $x$ to last. This changes every proper prefix exactly once and gives $U h z x$.

To traverse the complementary family with empty and full included, test the names of $U$ successively from the front by the extension rule. At a full assignment the order $z$, $x$ is constrained to be a chain if the assigned old set lies in $\mathcal{H}$, and is free otherwise. In either case start at $h z x$. Hold $h$ first for the corresponding two-name path, slide it down, then use the inverse path. The two-name path is stationary for a chain and a swap otherwise. Both actions give $z x h$.

Inductively the children of any test have the same endpoint action on the same starting list. Run the present child, slide the test name down and use the inverse of the absent child. Only the test name moves from first to last in the resulting action. All conditional families allow empty and full since exclusion requires exactly one of $x$, $z$. This proves the recursion and the join after the drop of $x$. Reversing the construction for $P^{-1}$ gives the suffix assertion.

\pdfbookmark[1]{3. A complete drawing with few drops}{sec52}
\sect{3. A complete drawing with few drops}

We give the path construction of [1, \S\S{}3--4]. The later cost estimate pairs the two orientations. Impose order within specified disjoint chains of names. An ideal contains the predecessors of each of its members. A complete path for this order must cover exactly the ideals.

\subh{Grids and their inverses}

For chains $C$, $D$ of lengths $c$, $d$, the grid $G$ takes $CD$ to $DC$. Drop the last member of $C$ through $D$, then its predecessor, continuing to the first. At rank $j$ the number from $C$ decreases one step at a time from $\min (c,j)$ to $\max (0,j-d)$. This determines every ideal of that size exactly once as a run. There are cd swaps and at most $c$ drops. An empty chain gives a stationary grid.

A bar denotes inverse endpoint action. Reverse pieces in time and invert each isolated slide, but replace a reversed grid by the opposite grid dropping $D$ through $C$. This costs at most $d$ drops. To justify the substitution start with literal reversal. The opposite grid has the same labeled endpoints, and covers the same local ideals in single runs. The surrounding rows are fixed. Hence every global prefix has the same occurrence and endpoint incidences. If present at both endpoints it fills the interval. Runs across joins are preserved.

\subh{An endpoint identity}

For a list $f$ of positive odd length $k$, let $\pi _{k}$ reverse the sequence of consecutive pairs after its first entry, preserve order inside each pair, and append the first entry. For example $\pi _{5}(12345) = 45231$.

\textbf{Lemma $2$ [1].} For $k$ free names $f$ followed by $Z = CD$, with $|C| = \ell$ arbitrary, a complete path $R(k,\ell )$ takes $fZ$ to $Z\pi _{k}(f)$. The chain $D$ is a parameter. The action on $f$ is independent of both lengths.

\textbf{Proof.} For $k = 1$ take $T(G,\bar{G})$. For $k = 3$ set $U = R(1,\ell )$ and use

\[
 T\big(T(U,\bar U),\,T(\bar U,U)\big).
\]

Starting with $a b c Z$, the first child ends at $a c Z b$. After dropping $a$, the inverse on $Z b$ gives $b Z$ inside the second child. The exit is $Z b c a$.

Suppose the result holds at $k$ and $k+2$ for all lengths. Construct $A$ on $f x C D$ with $x$ free. First treat $xC$ as a chain in $R(k,\ell +1)$. When $\ell = 0$ this suffices. Otherwise write $C =$ yC'. The exit is $x y C'D \pi _{k}(f)$. Drop $x$ to last and, between fixed $y$ and $x$, apply the inverse of $R(k,\ell -1)$ to $C'D \pi _{k}(f)$. This gives $y f C'D x$.

\pdfbookmark[1]{3.1. The endpoint identity and its count}{sec64}
\sect{3.1. The endpoint identity and its count}

The first part of A visits exactly the ideals in which presence of $y$ requires $x$. The others contain $y$ and omit $x$. Removing fixed $y$ identifies these with the ideals of the middle block of the last part. The slide switches these classes once at every proper rank, since $y$ immediately follows $x$ at its start. Thus A is complete, including the case $\ell = 1$ where the inverse has empty first chain.

Now define

\[
\begin{aligned}
 B&=T(A,\bar A),& H&=T(B,\bar B),\\
 I&=T(\bar B,R(k+2,\ell)),&R(k+4,\ell)&=T(H,I).
\end{aligned}
\]

For a free list $U$ of length $k+1$, the action of $B$ takes $p U Z$ to $U Z p$. Following the successive joins gives

\[
\begin{aligned}
 a\,b\,c\,U\,Z &\longrightarrow a\,c\,U\,Z\,b
                  \longrightarrow c\,U\,Z\,b\,a\\
 &\longrightarrow c\,b\,U\,Z\,a
                  \longrightarrow b\,U\,Z\,c\,a\\
 &\longrightarrow Z\,\pi_{k+2}(bU)\,c\,a
                  = Z\,\pi_{k+4}(abcU).
\end{aligned}
\]

The last pair in the reversed sequence is $(b$, $c)$. Each inverse receives its required exit list. All extensions are complete, proving Lemma $2$.

\subh{Counting the first-chain lengths}

Expand the recursion to its terminal grids, keeping empty grids and multiplicity. A grid reached in reverse retains its original dimensions for counting. Let $N(k,\ell )$ count these occurrences and $W(k,\ell )$ sum $c+1$ over them, with $c$ the first-chain length before inversion. Neither count depends on $D$. Four copies of $A$ occur in $H$, and two in $I$. For $V = N$ or $W$,

\[
\begin{aligned}
 V(k+4,\ell)&=6V(k,\ell+1)+6V(k,\ell-1)+V(k+2,\ell),\\
 V(k,-1)&=0,\\
 N(j,\ell)&=2^j,\quad W(j,\ell)=2^j(\ell+1)\quad(j=1,3).
\end{aligned}
\]

The zero term at $\ell = 0$ is precisely the omitted inverse branch. Substitution gives $W(k$, $\ell ) = 2^{k}(\ell +1)$. Thus with initial first chain empty, the number of grids and the sum of first-chain lengths are respectively

\[
 N_k=N(k,0),\qquad L_k=2^k-N_k. \tag{2}
\]

The normalized recurrence is a walk killed at height $-1$. Its survival estimate controls the number of times the drawing must change slope.

\pdfbookmark[1]{3.2. The survival estimate and substitution}{sec77}
\sect{3.2. The survival estimate and substitution}

Divide the recurrence for $N$ by $2^{k}$ at budget $k$. A step costs four units with probability $3/4$ and two otherwise. A four-unit step changes height by a fair independent sign. The other step holds. Presample the costs, stopping when their sum first reaches or exceeds $k-3$, so the remaining odd budget is $1$ or $3$. Stop immediately for $k = 1$, $3$. Hitting height $-1$ kills even on the last step.

Let $J$ be the number of signed steps up to this cost cutoff. From height zero, conditional on $J = j$, survival has probability

\[
 \rho_j=2^{-j}\binom j{\lfloor j/2\rfloor},\qquad
 N_k/2^k=\mathbb E\,\rho_J.
\]

Indeed, among walks with $h \le j/2$ negative signs the failures correspond to walks with $h-1$ negative signs by reflection through the first visit to $-1$. The inverse uses the first visit to $+1$. Subtraction telescopes over $h$, and a negative endpoint cannot survive.

Fix a small $\varepsilon > 0$. In the first $\lfloor (2/7-\varepsilon )k\rfloor$ presampled trials, the mean cost per trial is $7/2$ and the mean number of signs per trial is $3/4$. Chebyshev's inequality gives probability $O(1/k)$ that either the cost reaches $k-3$ or the sign count is below $(3/14-2\varepsilon )k$, with constants depending on $\varepsilon$. Otherwise $J$ is at least this large. Since $\rho _{j} \sim \sqrt{2/(\pi  j)}$ by Stirling's formula, letting $\varepsilon$ decrease gives

\[
 \limsup_{k\ {\rm odd}}\sqrt k\,N_k/2^k
 \ \le\ C_0,\qquad C_0=\sqrt{28/(3\pi)}. \tag{3}
\]

\subh{Freeing the second chain}

For odd $m \ge 3$ write $m-1 = a+d$ with $a$, $d$ positive odd and $|a-d| \le 2$. Repeat the outer induction of Lemma $2$ for $R(a,0)$ with $D$ now a list of $d$ free names. In its one-name base replace the initial grid $CD \to DC$ by the inverse of the original $R(d,0)$ whose second chain is $C$. The resulting two child actions are

\[
 CD\longrightarrow\pi_d^{-1}(D)\,C,\qquad
 D'C\longrightarrow C\,\pi_d(D').
\]

These are complete on one chain and $d$ free names. They undo one another on names around the one-name slide. All the previous joins work because they used only the endpoint action. The partition in $A$ never constrained $D$. This substitution is made before recursively taking bars. In particular the path with $C$ empty still traverses the free $D$ labels. Only an actual two-chain grid with an empty side is stationary by definition. The result $P$ is complete on $m-1$ free names.

\pdfbookmark[1]{3.3. Pairing a path and its inverse}{sec88}
\sect{3.3. Pairing a path and its inverse}

\textbf{Lemma $3$.} On $m$ free names, for odd $m \ge 3$, there is a complete path taking the first name to last, leaving the others in order. There is one with the opposite action. Both can be drawn with at most $D_{m}$ drops, where

\[
 D_m/2^m\le N_a/2^a+N_d/2^d,\qquad
 \limsup_{m\ {\rm odd}}\sqrt m\,D_m/2^m\le 2\sqrt2\, C_0. \tag{4}
\]

\textbf{Proof.} Use $T(P,\bar{P})$ and its barred version. In $P$ every outer grid of original first length $c$ is replaced by an inner path with the same multiset of inner lengths $h$, independent of $c$. Up to orientation the terminal dimensions are $c$, $h$. Thus there are $N_{a}N_{d}$ grids, accounting for $L_{a}L_{d}$ swaps. The non-grid swaps number

\[
 Y=2^{m-1}-m-L_aL_d .
\]

The recursion tree has one slide for every binary join and none for a unary passage. This includes the split in A. Hence at most $N_{a}N_{d}-1$ isolated slides occur in $P$, allowing slides of length zero. With the two orientations taken together, a grid costs at most $c+h$ drops. An isolated slide of length $q$ costs at most $q+1$ drops, because one traversal is a drop and the other takes at most $q$ single steps.

The additional outer slide costs at most $m-1$ in either direction. The required count is therefore at most

\[
\begin{aligned}
 &L_aN_d+N_aL_d+Y+(N_aN_d-1)+(m-1)\\
 &\hspace{8mm}=2(2^aN_d+2^dN_a-N_aN_d)-2.
\end{aligned}
\]

Equations (2) and (3), with $a$, $d \sim m/2$, prove (4).

\subh{Drawing the moves}

Start at strictly ordered heights with provisional slopes zero. For each drop choose a target in the intended gap of the passive rows at the current time, or below all of them. It is strictly below the moving row. Continue the passive rows on their lines for a short positive time. Their order and the target gap persist. Draw the moving row to the target in that time, choosing the duration so short that its slope is less than every current slope, including its previous one.

The moving line meets exactly the passed rows in their prescribed order. These crossings are transverse, strictly inside the interval and at distinct times because the passive rows maintain strict order. No other pair crosses. Every row is concave and piecewise affine. The total number of pieces is at most the number of rows plus the number of drops. A common positive affine rescaling in time and height gives any prescribed compact time interval of positive length and puts all heights strictly between $-1$ and $1$.

\pdfbookmark[1]{4. Preparing the two ends of a repeated drawing}{sec100}
\sect{4. Preparing the two ends of a repeated drawing}

Fix a sufficiently large $n$. Take $m$ the largest odd integer at most $(n-10 \log _{2} n)/2$. Define

\[
 e=\lceil\log_2(m-1)\rceil,\qquad
 b=4\left\lceil\frac{2m+2+e}{4}\right\rceil,\qquad
 \ell=b-m,\qquad p=n-b .
\]

Thus $m/n \to 1/2$ and $p \ge 9 \log _{2} n-6$. We shall keep $p$ outer controls around a consecutive list of $b$ names. The core consists of the $m$ labels $0$, $\ldots$, $m-1$. The following are the other names of the $b$-list.

\(\bullet\) There are $m-1$ temporary names $y_{1}$, $\ldots$, $y_{m-1}$. Together with the core they form the central block of length $D = 2m-1$.

\(\bullet\) There are $e$ separator names surrounding this block, and the three framing names $x$, $h$, $z$ of Lemma $1$. The remaining zero to three names are spares.

Let $Q$ be a complete path on $m$ positions with the first-to-last action. During each end stage below it acts just on the first $m$ positions of the central block. We describe the list orientation of the first half of the diagram.

\subh{Left end}

Start with the central list

\[
 y_1,\ldots,y_{m-1},0,1,\ldots,m-1 .
\]

For $j = 1$, $\ldots$, $m-1$, run $Q$ and then drop $y_{j}$ from central position $m$ past just the inactive labels $j$, $\ldots$, $m-1$. At entry to $Q$ its list is

\[
 y_j,\ldots,y_{m-1},0,\ldots,j-1 .
\]

After the call $y_{j}$ is last among these $m$ names. The extra drop puts it just before the previously retired temporary names. This proves the entry formula by induction. The final central list is

\[
 0,1,\ldots,m-1,y_{m-1},\ldots,y_1 .
\]

\subh{Middle and right end}

The long middle will restore every noncore position and perform $M$ calls on just the core with $M \equiv 1\bmod m$. Hence the right end starts at

\[
 1,\ldots,m-1,0,y_{m-1},\ldots,y_1 .
\]

At stage $j = 1$, $\ldots$, $m-1$ raise $y_{m-j}$ past the $j$ inactive labels $j-1$, $\ldots$, $0$ to central position $m$. Then run $Q$, whose entry list is now $j$, $\ldots$, $m-1$, $y_{m-1}$, $\ldots$, $y_{m-j}$. The call puts $j$ immediately ahead of the inactive labels. Induction gives the final central list $y_{m-1}$, $\ldots$, $y_{1}$, $m-1$, $\ldots$, $0$.

\pdfbookmark[1]{4.1. Separating and completing the stages}{sec118}
\sect{4.1. Separating and completing the stages}

Within a stage the $Q$ call changes only central prefix ranks less than $m$. The extra temporary slide changes only ranks at least $m$, each once. Other central prefixes persist. Consequently a stage in isolation has no returning prefix.

\subh{Reflected schedules}

Given $s$ control names around a block, order their nesting from outside inward. On each side take the farther names first, interleaving the two sides in any order consistent with this. The outermost is at the first or last position. Leave it there for the first recursive child, slide it through the remaining block, and take the second child with this control at the opposite end. Use the current list at every entry. With no controls one executes an assigned path on the inner block.

There are $2^{s}$ inner calls, with a single control slide between successive calls. Only the outermost control finishes on the opposite side. Indeed, the outermost control of the children toggles twice, and all deeper ones are restored by each child. Within each side the nesting fixes the order. At the inner calls the masks of controls that have switched sides from their initial positions are

\[
 i\mathbin{\mathrm{xor}}\lfloor i/2\rfloor,\qquad 0\le i<2^s,
\]

with the outermost bit most significant. The second child starts with the inner top bit toggled. This runs the inner reflected list backward, giving the stated formula by induction. This describes side changes at the inner calls, independent of the path used inside.

\subh{The separator schedule}

Use the $e$ separators as such controls around the central block, starting all in front. Use the first $m-1$ of the $2^{e}$ placements for the left stages and stop immediately after the last assigned stage. To prove that no prefix returns, temporarily fill remaining placements with stationary paths and complete the schedule. Each child is complete on its own family of prefixes. The extension rule in \S{}2 preserves this property under every join. Truncation preserves it as well.

For the right stages use the same separator moves in reverse order and direction. To see the assertion in this case, feed the literal inverses of the right stages, in reversed stage order, through the preceding truncated schedule and then reverse the entire result. The separator locations at right entry are exactly those at left exit. Their positions do not depend on the names in the central block.

Hold the spares first throughout each such end. This adds only fixed prefixes and a fixed union to every varying prefix. Apply Lemma $1$ on the $b-3$ names in each case. We have a complete $b$-name path ending with the framed left end, and another beginning with the framed right end. At the two interfaces with the long middle, all names outside the core have the same positions and order.

\pdfbookmark[1]{4.2. Adjusting the endpoint permutations}{sec129}
\sect{4.2. Adjusting the endpoint permutations}

\textbf{Lemma $4$.} On $b$ free names, with $b$ a positive multiple of four, any permutation can be attained by any prescribed number $r \ge 4$ of complete paths of matching parity.

\textbf{Proof.} A complete path on $k$ names has sign $(-1)^{k-1}$ for $k \ge 1$. We prove by induction for $k \ge 3$ that two complete paths suffice to take list $X$ to any even target $Y$ unless the two extreme names exchange ends with one another. For $k = 3$ the two rotations are complete actions and their pairwise products give all even permutations.

Suppose $y_{k} \ne x_{1}$. If only $y_{1} \ne x_{k}$ holds, reverse both lists and finally reflect every path. Choose an intermediate list $V$ of sign $(-1)^{k-1}$ relative to $X$, with

\[
 v_1=y_k,\qquad v_k=x_1 .
\]

We will use two extensions with the first name dropping to last. Their pairs of children must take $x_{2}$, $\ldots$, $x_{k}$ to $v_{1}$, $\ldots$, $v_{k-1}$, and then $v_{2}$, $\ldots$, $v_{k}$ to $y_{1}$, $\ldots$, $y_{k-1}$. Each of these actions is even by the chosen sign. For $k = 4$ the base case always works.

For $k \ge 5$ the first child pair can fail the induction hypothesis only if $v_{1} = x_{k}$ and $v_{k-1} = x_{2}$. The second can fail it only if $y_{1} = v_{k}$ and $y_{k-1} = v_{2}$. Each excludes at most $1/(k-2)$ of all admissible middle permutations of the given parity, since $k-2 \ge 3$. Their union cannot cover the choices. This proves the induction.

When both extreme names exchange ends, first use an even three-cycle of the first three positions, leaving the last fixed. Both legs now satisfy the two-path assertion for $b \ge 4$. An even target therefore takes at most four paths. An odd target takes at most five by first using one left rotation, which is odd for even $b$. Left rotation exists by extension with mutually inverse children, starting from a singleton. A path and its inverse pad by two.

\subh{Ordinary complete paths on the inner list}

At the end of the left path the core is consecutive. Surround it by the $\ell$ remaining inner names using the reflected schedule of \S{}4.1. At each core placement use $Q$. This is complete on $b$ names by the extension rule. It shifts the core order $2^{\ell }$ times, toggles just the outermost inner control and restores all others. Continue such paths on the lists received, using the same nesting.

After an even number $J$ of these paths all the noncore positions are restored and the total shift is $M = J2^{\ell }$. We choose $M \equiv 1\bmod m$ so that the next path starts with the framed right end. Any outer control slides inserted between whole $b$-name paths leave their internal order alone. In the ordinary portion, there is exactly one control slide between adjacent $Q$ calls, even at a change of $b$-name paths.

\pdfbookmark[1]{4.3. The two cuts of the circle}{sec140}
\sect{4.3. The two cuts of the circle}

Take the reflected schedule on the $p$ outer names around the $b$-list, with all outer controls first. Number its $2^{p}$ inner placements from zero. The placement with all outer controls below has index $t$ with binary digits $1010\ldots$ of length $p$, by solving the exclusive-or equations. At this placement those names occur in reverse order.

If $t$ is even, cut immediately before placement $t$, after the slide entering it. If $t$ is odd, cut immediately after it, before the next slide. Thus the two numbers of placements are even, and each is at least $2^{p}/4$ for large $p$. Call either number $H$ in the following allocation.

\subh{The lists at the cut}

Start the inner list at $I$ with all its controls above the core and the core in order $m-1$, $\ldots$, $0$. Give the noncore names distinct position numbers $m$, $\ldots$, $n-1$ so the entire initial order is $n-1$, $\ldots$, $0$. Require the first half of the inner paths to take $I$ to its reverse. For the second half reverse all $b$-name lists of a fresh construction, taking the reverse of $I$ to $I$. The outer schedule continues unchanged. Reversing lists complements the prefix sets after replacing rank $j$ by $b-j$, so preserves completeness.

In the first half take $Q$ from Lemma $3$. In the second choose the abstract $Q$ by reversing the lists of the efficient last-to-first path of Lemma $3$. Its action before reflection is first-to-last. After reflection it is precisely the efficient last-to-first path that will be drawn. This avoids any assumption about the cost of reflecting a sequence of drops.

\subh{Allocation}

For each half use a left path, $J$ ordinary paths and a right path. The remaining $D' = H-J-2$ calls adjust the entry and exit lists. Choose $J$ even, $J2^{\ell } \equiv 1\bmod m$, with

\[
 10\ \le\ D'\ <\ 10+2m .
\]

There is one such even residue modulo $2m$ because $m$ is odd. The budget makes $J$ positive. Split $D'$ into two counts each at least $4$. Either entry parity is possible, so match the prescribed start of the left path. The exit parity is then automatic because every path is odd, $H$ is even, and reversing $b$ positions is even. Lemma $4$ supplies both adjustments.

At the cut all $n$ names are reversed. At the end only the outermost control has changed sides. Before closing, the path is complete by recursive extension. Raise that last control to first. At every proper rank this restores exactly the starting prefix, joining its initial run around the cut. The circuit closes with one cyclic run per subset and $(2^{n}-n-1)+(n-1) = 2^{n}-2$ swaps.

\subh{4.4. Fixing the profiles for each half}

The schedule works with the unmodified drawing of \S{}3.3. To obtain the better coefficient in Appendix B, make the following choices before building the two ends. In this subsection $D$ denotes the adjustment count $D'$ of \S{}4.3.

\textbf{Choose the two physical words first.} Follow Appendix B in the actual traversal of each stopped inner subtree, after choosing all inversions and opposite grids. Within a stop commute only adjacent events on disjoint position pairs. The lexicographically greatest word joins consecutive descents in each name's history into one drop by Lemma $5$. Outside these stops retain the prescribed joins, using the order of the actual drawing for any straight grid. A grid preserves the per-rank sequence since the number of first-chain names decreases one at a time. In a surrounding block every changing prefix just acquires the fixed earlier names. Thus ordered arrivals at each rank, endpoint actions and completeness survive. The chronology across unrelated ranks may change.

Let $T_{+}$ move the first input to last and $T_{-}$ the last to first. In the abstract first half use $T_{+}$. In the abstract second half first replace every rank $j$ of $T_{-}$ by $m-j$. Build \textbf{every} full and partial stage with that half's chosen word. Rebuild both separator paths, frame the literal inverse of the actual left fragment, then reverse that completed word. Frame the actual right fragment forward. Use literal inverses wherever completion calls for them. Reflect the $b$-name lists only in the second half, leaving the outer schedule running forward. This gives $T_{-}$ on the physical block. Finally extract both exceptional words from each resulting half, including the appropriate cut slides and the closing rise. Endpoints alone cannot specify this procedure.

For the explicit allocation below, $n \ge 67$ suffices. Use the largest odd $m \le (n-10 \log _{2} n)/2$, $e = \lceil \log _{2}(m-1)\rceil$, $b$ the least multiple of four $\ge 2m+2+e$, and $p = n-b$. Set $t_{0} = \operatorname{floor}(2^{p+1}/3)$. Cut after $t_{0}+(t_{0}\bmod 2)$ placements. For even $t_{0}$ the incoming slide ends the first half. For odd $t_{0}$ the outgoing slide starts the second. In either half with $H$ placements, choose the unique even $D$ in $[10,10+2m)$ giving $J = H-2-D$ and $M = J\cdot 2^{b-m} \equiv 1\bmod m$. Odd $m$ gives uniqueness, $H \ge 2^{p}/4$ gives room, and four or five entry paths meet the required parity with at least four exit paths. This threshold concerns the schedule.

\textbf{One drawing per half.} Fix one normalized profile per role of the chosen physical word. In output cell $t$ the core name $i$ reads $d = t-i$ exactly when $0 \le d < L = M+m-1$. It uses role $d\bmod m$. Supply every missing role with the very same profile on its actual temporary name, before applying the core-only correction. At left stage $j$ the active core list is $0,\ldots ,j-1$ in the first half. At right stage $j$ it is $j,\ldots ,m-1$ since $m$ divides $L$. Reverse both lists in the other half. Each retained role finishes in the input slot of its successor. Inactive core names stay in a consecutive block. No gap needs a core exchange.

\pdfbookmark[1]{5. How one row serves many copies}{sec157}
\sect{5. How one row serves many copies}

Each half gets its own drawing with time increasing from left to right in its own coordinates. Greater outward height means earlier in the list. Write $\sigma = +1$ for the first half and $\sigma = -1$ for the second. Subscripts $+$ and $-$ distinguish their possibly different counts. For one half put

\[
 L=M+m-1,\qquad m\mid L.
\]

There are $m-1$ left stages, $M$ full calls and $m-1$ right stages. Give their $m$-row calls consecutive integer times $t = 0$, $\ldots$, $L+m-2$. Index the stored cells by $d = 0$, $\ldots$, $L-1$. The master holds just one row of the $m$-row template per stored cell.

\subh{Roles and actual names}

Number the template rows by roles $0$, $\ldots$, $m-1$ so the top-to-bottom input is $m-1$, $\ldots$, $0$ in the first chart and $0$, $\ldots$, $m-1$ in the second. Draw the complete rotating template of \S{}4.3 as in \S{}3.3 on $[-1/4$, $1/4]$, with heights of absolute value less than $1$. Call the profile of role $r$ by the name $H_{r}$. In either orientation each role $r$ ends in the position initially occupied by $r+1$ modulo $m$.

At time $t$ core label $i$ reads stored index $d = t-i$. If $0 \le d < L$, give it role $d\bmod m$. The unavailable roles are supplied by the temporary names in the call. Here is the arithmetic in the first chart, with the corresponding lists reversed in the second.

\(\bullet\) At $t = j-1$ for $1 \le j < m$, the available roles in descending order are $j-1$, $\ldots$, $0$. They give the names $0$, $\ldots$, $j-1$ at the bottom of the active list, as required on the left.

\(\bullet\) At $t = m-1$ the full list is $0$, $\ldots$, $m-1$. Each subsequent full call sees the left rotation of its predecessor's input. Indeed each retained core label advances one role and this is exactly its exit position from the preceding call.

\(\bullet\) At $t = L+j-1$ for $1 \le j < m$, the available roles in descending order are $m-1$, $\ldots$, $j$ because $L$ is a multiple of $m$. These give $j$, $\ldots$, $m-1$ at the top of the active list on the right.

Thus between successive calls the retained core labels keep their relative order. An entering label comes in beneath the others on the left. A departing label has moved beneath the retained ones on the right. The inactive core labels lie below the active block, in increasing order at the left and decreasing order at the right. Reverse all these comparisons in the second chart. No gap between calls needs any two core labels to cross.

\pdfbookmark[1]{5.1. A five-label example}{sec168}
\sect{5.1. A five-label example}

To see why the shifts work, set $m = 5$ and use $M = 6$ full calls for this local illustration. Then $L = 10$. Each row of the table is an output time. The five entries give the names filling the five template positions in the first chart, before its call. The positions have roles $4$, $3$, $2$, $1$, $0$ in that order. The last column lists the inactive core names in their actual order, omitting all other controls.

\[
\begin{array}{c|ccccc|l}
t&4&3&2&1&0&\text{inactive}\\ \hline
0& y_1&y_2&y_3&y_4&0&1,2,3,4\\
1& y_2&y_3&y_4&0&1&2,3,4\\
2& y_3&y_4&0&1&2&3,4\\
3& y_4&0&1&2&3&4\\ \hline
4&0&1&2&3&4&\\
5&1&2&3&4&0&\\
6&2&3&4&0&1&\\
7&3&4&0&1&2&\\
8&4&0&1&2&3&\\
9&0&1&2&3&4&\\ \hline
10&1&2&3&4&y_4&0\\
11&2&3&4&y_4&y_3&1,0\\
12&3&4&y_4&y_3&y_2&2,1,0\\
13&4&y_4&y_3&y_2&y_1&3,2,1,0
\end{array}
\]

Stored cell $d = 4$ carries just role $4$. At $t = 4$, $5$, $6$, $7$, $8$ it serves labels $0$, $1$, $2$, $3$, $4$, respectively. It contributes only one copy of its bends to the master. The same reasoning holds for each of the ten stored cells. In a partial call the missing rows are real graphs on temporary names. They cost extra only near the ends.

\subh{Two failed shortcuts}

For three roles the complete rotating word $2$, $1$, $2$, $1$ starts at $2$, $1$, $0$. Deleting role $2$ gives the successive distinct orders $1$, $0$ then $0$, $1$ then $1$, $0$. The singleton prefix returns. Thus projecting away the unavailable row would already fail at the second cell.

Even with temporary names, removing separators can fail. Start at $a$, $b$, $0$, $1$, $2$. Apply that word on $a$, $b$, $0$, reaching singleton $0$ and ending at $b$, $0$, a. Drop a past $1$, $2$. The next call on $b$, $0$, $1$ ends at $0$, $1$, $b$. Singleton $0$ has returned after singleton $b$. The reflected separator schedule prevents this repetition in the full set of names.

\pdfbookmark[1]{6. Encoding the two drawings on one boundary}{sec175}
\sect{6. Encoding the two drawings on one boundary}

Give all $m$ core labels the same site of the master and each noncore label its own site. Each site holds one graph per chart. First we prescribe the graphs assuming the following map of stored coordinates $(y$, $v)$ to output coordinates $(x$, $v_{\mathrm{out}})$ for position $i$,

\[
 x=y+i,\qquad
 v_{\rm out}=v-iy-i^2/2-\mathrm{1}_{\{i<m\}}\,\sigma\mu\eta_\sigma i^2.
 \tag{5}
\]

Here $\mu > 0$ is common and $\eta (\sigma ) = \gamma /R(\sigma )$ for a common $\gamma > 0$ and fixed positive distances $R(\sigma )$ given in \S{}7. We realize (5) as the limit of direct motions. The opposite signs of the final term are essential since a single translation acts on both ends of a copy.

\subh{A common concave function}

For each integer $d$ let $I_{d} = [d-1/4$, $d+1/4]$. Subdivide the gap from $I_{d}$ to $I_{d+1}$ into four equal intervals. Interpolate $-y^{2}/2$ at all these knots, linearly on each cell and each gap interval, obtaining $B$. The slope on $I_{d}$ is $-d$ and at every knot the slope strictly decreases. The entire grid is invariant under integer translation. Equality at knots and linearity give

\[
 B(y+i)=B(y)-iy-i^2/2 \quad(i\in\mathbb Z). \tag{6}
\]

Store graphs $B+\mu F$ on the cells from $-W$ to $W$ and their gaps, taking the same integer $W$ in both charts, say

\[
 W=101(L_++L_-+n+10).
\]

Extend the two terminal lines indefinitely. The data $F$ will be continuous, concave and piecewise affine on each cell, and affine on each gap interval. No concavity is needed across the fixed knots for $F$. After all data are chosen, take $\mu$ small enough that the strictly decreasing slope jumps of $B$ at these finitely many knots dominate every change of slope of $\mu F$ there. Hence all stored graphs are concave.

\subh{Comparing heights}

Subtract the common output $B(x)$ and divide by $\mu$. By (5) and (6), the core scores are

\[
 F(x-i)-\sigma\eta_\sigma i^2 .
\]

There is just one function $F$ for the core in each chart. For any control name the output score can be specified independently and stored with its time argument shifted back, by setting $F_{i}(y)$ equal to the requested score at $y+i$. This works at the same integer grid. All terminal cell data will be constant, so their terminal slopes before (5) are exactly $W$ and $-W$.

\pdfbookmark[1]{6.1. The two exceptional drawings}{sec189}
\sect{6.1. The two exceptional drawings}

Use $F(y) = H_{d\bmod m}(y-d)$ on $I_{d}$ for $0 \le d < L$. This implements the stored sequence of \S{}5. Temporary names supplying missing roles get the corresponding $H$ profiles directly in the output. The resulting constant perturbations of the core rows will be made sufficiently small.

Place all swaps of the half preceding the first left stage in a single exceptional output cell $I_{a}$. Place all those following the final right stage in $I_{c}$, where

\[
 a=-4m-10,\qquad c=L+4m+10 .
\]

This includes any necessary outer slides next to the halfway cut and the final return at the end of the second half. Draw the two paths on all $n$ names by the rule of \S{}3.3 using, if necessary, one drop per exchange. Write $P_{i}^{u}$ for row $i$ of the drawing at $u = a$, $c$ in local time $[-1/4$, $1/4]$, scaled into $(-1$, $1)$.

Put $\eta = \eta (\sigma )$ in this chart. Choose the common $\gamma$ so small that $\eta (3W+n)^{2} < 1/20$ in both charts and that independent constant height changes of absolute value at most $\eta n^{2}$ preserve the repeated drawing. To see the latter, choose disjoint small intervals about its finitely many exchanges. On each, the crossing pair is affine with unequal slopes, the order reverses strictly between the endpoints and all other comparisons stay strict. On the compact remainder all comparisons have positive margins. These conditions persist.

Choose a common $0 < \tau < \min (\eta _{+},\eta _{-})/4$. On every other stored core cell set $u = a$ for $d < 0$ and $u = c$ for $d \ge L$. Put

\[
 F(y)=\sigma[-10+\eta(d-u)^2]+
 \begin{cases}
 \tau P^{u}_{u-d}(y-d),&0\le u-d<m,\\
 0,&\text{otherwise}.
 \end{cases} \tag{7}
\]

At output time $t = u$, core label $i$ sees $d = u-i$. The quadratic terms cancel and its score is $-10\sigma +\tau P_{i}^{u}(x-u)$. Give the controls the same formula using their own rows. Thus the entire exceptional drawing occurs there.

At another time $t$ on that side, a core score from (7), before its possible $\tau$ correction, is

\[
 \sigma\big[-10+\eta((t-u)^2-2(t-u)i)\big]. \tag{8}
\]

For distinct $i$ these scores are separated by at least $2\eta$ when $t \ne u$. Thus all other occurrences of the exceptional profiles are strictly separated. They cannot introduce a further exchange. Each such profile is stored on just one cell, and these corrections are far from the repeated part.

\pdfbookmark[1]{6.2. Orders and joins}{sec201}
\sect{6.2. Orders and joins}

In the first chart (8) gives decreasing order of core indices before $a$, increasing order after a until the calls, decreasing order after the calls until $c$, and increasing order after $c$. These are exactly the core orders at the ends of the exceptional paths. Reverse all comparisons in the other chart.

For $0 \le t < m-1$, inactive indices have $t-i < 0$ and use $a$, giving increasing order in the first chart. At the right end inactive indices have $t-i \ge L$ and use $c$, giving decreasing order. They all have scores close to $-10\sigma$, strictly separated from the moving rows near zero. The control names besides those in the call can use constant levels in the prescribed order outside the moving block. The inactive core names are consecutive and any intervening controls can be put in the gaps between blocks.

In cells with no call or exceptional path, keep all names in their required positions. Formula (8) has fixed separated levels across each cell up to errors less than $\tau$. Constant control levels fitting strictly between or beyond the relevant ranges are therefore available. Near either extreme of the entire stored range put the controls in successively ordered constant levels beyond all core scores as specified by the initial and final lists. These prescriptions can be made for all output cells needed by the separate control sites, including the shifted terminal cells.

\subh{Gaps}

Make the core data interpolate linearly across the full gap between neighboring cells. Its output scores after subtraction of $B$ are then affine over the full gap. The two endpoint orders on core names agree by \S{}5 and the preceding comparisons. No two core names cross in a gap.

The changes required in a gap are slides of noncore names. Between ordinary calls there is just one. Between two end stages there is a temporary slide and a separator slide. At an interface with the ordinary part there can be a temporary slide and an outer slide between successive $b$-name placements. Other work fits inside the two exceptional cells. In particular four subintervals suffice.

Assign at most one slide to each gap subinterval. At every interior knot give the controls any heights respecting the required order relative to the actual core values there. Those values are distinct. Interpolate the control scores linearly between knots. The endpoints are strict. On a sliding subinterval only pairs inverted by the slide cross, exactly once, since the differences are affine. The crossed names preserve their own strict order, so the crossing times are distinct and occur in the correct order. A subinterval without a slide preserves all comparisons.

Thus the finite graphs on their common range perform precisely the required exchanges. In every case these occur in interiors of straight pieces, away from the fixed knots. The perturbations in the repeated drawings preserve interior crossings, since the chosen small neighborhoods avoid all their bends.

\pdfbookmark[1]{6.3. Terminal lines and the physical scale}{sec210}
\sect{6.3. Terminal lines and the physical scale}

All intended exchanges occur at $|x| < W/4$. The common comparison range contains $[-W+n$, $W-n]$. This already suffices for the second chart after clipping. The first chart must also be controlled beyond both ends of the stored range.

For $i < j$, at $x = -W+j$ the $j$ graph is in its left terminal cell. Both graphs there have slope $W-j$ in the output coordinates of (5), since the $i$ graph uses cell $-W+j-i$. Their data are constant on these cells. The $j$ graph is strictly higher, as required by the initial order. To the left it continues as this same line, while the concavity of the $i$ graph bounds it by its own parallel supporting line. So they stay separated. At $x = W+i$ use instead the higher terminal line of the smaller position $i$ and the parallel supporting line of $j$. The intervening strips have both graphs present and use the preceding cell comparisons and interpolation. This proves separation on the entire real line of the first chart outside the intended program.

\pdfbookmark[1]{7. Constructing the common polygon}{sec213}
\sect{7. Constructing the common polygon}

Use the clockwise angle convention

\[
 u(\theta)=(\sin\theta,\cos\theta),\qquad e(\theta)=(\cos\theta,-\sin\theta).
\]

Write $u = u(0)$ and $e_{0} = e(0)$. Let $J$ be clockwise rotation by a quarter turn, so $Ju(\theta ) = e(\theta )$. Choose the least odd integer $P \ge \max (11,n-m+1)$ and set $\delta = \pi /(9P)$.

Take the reference body cut out by $p \cdot u(k\delta ) \le 1$ for integers $k$ modulo $18P$, omitting exactly $k \equiv 9\bmod 18$. This body is invariant under rotations through $2\pi /P$. It has a top side centered at $u$ and a lower vertex $-Hu$ with $H =$ sec $\delta$. Here $H$ denotes a distance, unrelated to the placement count. Put

\[
 z_0=(4-H)/5,\quad Z=z_0u,\qquad
 R_+=1-z_0,\quad R_-=H+z_0=4R_+.
\]

Assign distinct multiples $\beta$ of $2\pi /P$ to the core site and to the separate control sites. Each site has a top and a bottom location, obtained by rotating the two reference locations by $-\beta$. These $2P$ possible locations are distinct since $P$ is odd. In particular the lower vertex normals omitted above are precisely the directions opposite the top centers. This is where the two drawings fit on a single polygon.

\pdfbookmark[1]{7.1. Supporting lines and direct motions}{sec220}
\sect{7.1. Supporting lines and direct motions}

Let $\lambda > 0$ tend to zero after fixing $n$ and all previous parameters. Put

\[
 C=(3W/5)R_-\tan\delta,\quad U_+=u,\qquad U_-=-(H-\lambda C)u .
\]

In chart $\sigma$ the physical point associated to stored coordinates $(y$, $v)$ is

\[
 U_\sigma+\sigma R_\sigma(\lambda y e_0+\lambda^2 v u). \tag{9}
\]

Replace the reference supports in directions $k \equiv 0\bmod 18$ by the top graphs. Retain all other reference inequalities, including both sides at every lower vertex. For each assigned site, intersect with the two families of half-planes below the graph lines in the coordinates (9), rotating each family by $-\beta$ to put it on the master. At each unassigned site use the two lines with slopes $\pm W$ and intercept zero in both charts.

All graphs are concave and extended by their terminal lines, so the intersection of their lower half-planes gives exactly the desired hypograph in the local coordinates. For example before moving a site to its master location, the line $v = qy+r$ imposes

\[
 \sigma (u-\lambda q e_0)\cdot p
 \le h_\sigma+\lambda^2R_\sigma r,\qquad
 h_+=1,\quad h_-=H-\lambda C .
\]

The limiting intersection is the reference polygon. The top constraints coincide with the replaced horizontal supports, and the limiting lower bisectors support the old vertices. Boundedness follows already from the retained inequalities. A fixed disk about the origin survives since all limiting inequalities have positive slack there and the list is finite.

\subh{Moving each copy}

For position $i$ rotate the whole master first by its site angle $\beta _{i}$. Next rotate about $Z$ clockwise by $\lambda i$. Finally translate by $-\lambda ^{2}\mu \gamma i^{2}u$ for a core copy, and by zero for the controls. These are direct motions, with all core copies using exactly the same master site.

In the output use the same coordinates (9) with $(x$, $v_{\mathrm{out}})$. The displacement of the pole in the tangential direction is $\sigma R(\sigma )\lambda i+O(\lambda ^{2})$. The normal displacement due to the rotation, including that of the tangential term of (9), is

\[
 -\sigma R_\sigma\lambda^2(iy+i^2/2)+O(\lambda^3).
\]

The change of the lower pole by $O(\lambda )$ does not affect these leading terms. The translation contributes $-\sigma \mu (\gamma /R(\sigma ))i^{2}$ to the scaled height of the core. Hence the limiting graph map is exactly (5).

\pdfbookmark[1]{7.2. Persistence and clipping}{sec234}
\sect{7.2. Persistence and clipping}

On every bounded chart interval the transformed straight pieces, their finite knots and their slopes converge to those given by (5). For instance the tangential component along each graph piece has derivative tending to $1$ in the scaled abscissa. For fixed $n$ there are finitely many pieces. The resulting graphs converge uniformly on compact intervals. At each prescribed crossing a small closed neighborhood lies on just the two relevant affine pieces for that pair, with nonzero slope difference, strict reversed endpoint orders and all other comparisons strict. These properties persist. Outside such intervals the compact strict comparisons have a positive minimum margin.

At the top center every other site and the old adjacent sides have fixed slack in the limit. At the lower vertex only its own new graph and the two old incident sides can be active there. The other limiting constraints have strict slack. We next locate the change from graph to old side.

\subh{Clipping the lower graph}

Let $X$ denote physical horizontal position, positive to the right. The old lower vertex has incident lines with downward height envelope $H-|X|\tan \delta$. Under the small motion its abscissa becomes

\[
 X_i=-\lambda R_- i+O(\lambda^2).
\]

Its downward height is $H+O(\lambda ^{2})$ and the slopes of the two lines change by $O(\lambda )$. The new lower graph has downward height $H-\lambda C+O(\lambda ^{2})$ on bounded scaled intervals. Using $X = -\lambda R_{-}x$, the incident height minus the new graph height is

\[
 \lambda R_-\tan\delta\,(3W/5-|x-i|)+O(\lambda^2).
\]

Thus the two changes occur at $x = i \pm 3W/5+o(1)$. They are unique on the respective sides because the old line slopes are bounded away from zero while all graph slopes in physical coordinates are $O(\lambda )$ for fixed $n$. Their absolute abscissas lie between $W/2$ and $4W/5$. The program survives intact.

In these outer bands the lower chart has strict order with smaller positions higher in outward height on the physical right, where $x < 0$. On the left the order reverses. The relevant incident lines have the same strict order, by the leading term above, uniformly for the finitely many pairs. The minimum of two heights preserves a strict comparison when both component comparisons have the same sign. This handles even an overlap in which one copy is clipped and another still uses its new graph. For $|x| \ge 4W/5$ sufficiently near the lower vertex only the relevant incident side remains, by the slope comparison.

\pdfbookmark[1]{7.3. Excluding contacts on unused arcs}{sec244}
\sect{7.3. Excluding contacts on unused arcs}

This step controls all the copies of each local design that are carried to other parts of the boundary. The first site rotations preserve the reference polygon. At a point $p$ of a reference side of outward normal $u(\theta )$, the normal velocity for unit clockwise angular speed about $Z$ is

\[
 V(p,\theta)=J(p-Z)\cdot u(\theta)
             =-p\cdot e(\theta)-z_0\sin\theta. \tag{10}
\]

For $0 < \theta < \pi$ this is strictly negative. In fact the least tangential coordinate on that side is $-\tan (\delta /2)$ when the preceding normal gap is $\delta$. Use $z_{0}\sin \delta > \tan (\delta /2)$. If the preceding normal was omitted, the least coordinate is $-\tan \delta$ and the side is at least $8\delta$ from both poles. Use $z_{0}\sin (8\delta ) > \tan \delta$. Both inequalities follow from $P \ge 11$, for example $z_{0} > 0.59$ and $\delta < 0.032$. On the left reflection gives the opposite sign. On the top horizontal use $-p_{x}$. A bisector at an omitted normal away from the lower pole is a positive combination of neighboring normals with the same strict sign.

\subh{Comparing constraints to first order}

Suppose extra contacts occur for arbitrarily small $\lambda$. Pass to a sequence with a fixed pair, a limiting contact $p$ on the reference boundary and fixed active line indices. The existence of a boundary limit follows from boundedness and the finite list of converging supporting inequalities, one of which is tight. First suppose $p$ is neither working pole.

After the site rotations, before the small motions, each limiting active inequality can be paired with a constraint of the other copy differing by $o(\lambda )$ at points tending to $p$. Use the normalization in \S{}7.1. For retained sides the constraints coincide. At a replaced top side away from its center only the appropriate terminal line can be exposed. Its slope is the same $\pm \lambda W$ at every site and the intercepts differ by $O(\lambda ^{2})$. At the center the slopes can differ by $O(\lambda )$ but their effect is $o(\lambda )$ since the local abscissa tends to zero. At a replaced lower vertex all cap lines have the same first-order offset $\lambda C$ and again their slope differences contribute $o(\lambda )$. The argument applies to one active line at a time even at a corner.

By (10) all possible active normals at $p$ have the same strict velocity sign. Select the copy with larger outward velocity at these normals, and an active constraint of that copy. Pulling a contact back through the two small motions changes the signed violation in the other copy by $\lambda (i-j)V(p$, $\theta )+o(\lambda )$, with $i$ the chosen position and $j$ the other. This is positive. The paired inequality is therefore violated, a contradiction.

\pdfbookmark[1]{7.4. The two poles and strict regions}{sec252}
\sect{7.4. The two poles and strict regions}

At a working pole, bounded scaled abscissas were handled by the graphs and clipping. To finish the exclusion argument consider a sequence tending to a pole with $|X|/\lambda \to \infty$, passing to a subsequence on one side.

At the top pole only the corresponding terminal lines are exposed. Their physical slopes are $\lambda (q-i)+O(\lambda ^{2})$, with the same $q = W$ on the left or $q = -W$ on the right before the small rotations. The intercepts are $1+O(\lambda ^{2})$. The slope difference between distinct positions has a nonzero term of order $\lambda$. Its product with $X$ dominates the intercept difference, excluding a contact.

At the lower pole the relevant incident side has taken over by \S{}7.2. The same side is used by both copies since the vertex shifts are $O(\lambda )$. Its normal velocity at the old vertex is nonzero, with opposite signs on the two sides. The fixed choice of side gives the strict comparison as in (10). This exhausts all possible limiting contacts. Thus for sufficiently small positive $\lambda$ the only meetings are the $2^{n}-2$ intended proper crossings.

\subh{Every strict set occurs and is connected}

Choose one sample between consecutive exchanges in each chart, including initial and final strict orders. At the selected abscissas the upper or lower graph heights are the true outward endpoints of the vertical sections. These physical abscissas tend to zero. A common disk survives, so $(X$, $0)$ is strictly inside every copy there. A point at intermediate outward height between two neighboring endpoints is strictly inside exactly the copies in the corresponding prefix, by convexity of each section. The origin and a distant point give the full and empty sets. Section $4.3$ therefore supplies every required strict witness.

The first half reverses the complete order, so every pair meets. The union of the boundaries is a connected plane graph. After suppressing corners of degree two its $v = 2^{n}-2$ vertices have degree four, hence it has $2v$ edges and $v+2 = 2^{n}$ faces. Strict membership is constant on each face. There are $2^{n}$ different strict witnesses by pattern, forcing exactly one face per pattern. In particular no disconnected extra component is possible, including in the exterior.

\subh{Rational realization}

Remove redundant constraints and collinear subdivisions of the common polygon. Its genuine corners have strict turns. The finite list of proper crossings, the strict witnesses and all the disjoint edge pairs persist in a sufficiently small neighborhood. One can use disjoint neighborhoods of the crossing points and positive distances for disjoint compact segments. Approximate the common vertices and the translations by rationals, and approximate each rotation by a rational point on the unit circle via the rational half-angle parametrization. This preserves direct congruence exactly. The same argument gives the required connected regions after approximation.

\subh{7.5. Simultaneous choice of scales}

Use the two extreme slopes $\pm W$ at unused sites in both charts as in A.5. Take $W = 101(L_{+}+L_{-}+n+10)$. Protect the crossings of \textbf{both} drawings inside straight pieces. Choose $\eta _{+}$ so the shifts of size at most $\eta _{+}n^{2}$ preserve the protected signs and $\eta _{+}(3W+n)^{2} < 1/20$. Put $\gamma = R_{+}\eta _{+}$, $\eta _{-} = \eta _{+}/4$ and $0 < \tau < \eta _{-}/4$. By (7)--(8) each exceptional drawing aligns once. Elsewhere on its side the differences of core bases are at least $2\eta$ before errors of at most $\tau$ per row. Insert quiet controls strictly between the resulting ranges or beyond them. Interpolate the shared core once across each gap. Fit controls at the quarter knots to those actual values after each prescribed slide. Passive rows stay ordered, so a moving control meets exactly its intended partners in order.

Add $\mu$ times the scores to the translation-compatible baseline (6), taking $0 < \mu < 1/(64A)$ for $A \ge 1$ bounding the data and absolute slopes. This preserves concavity since the baseline slope drops by at least $1/8$ at its knots. With clockwise rotations $R$, site $\beta _{i}$, and notation of \S{}7, use the same master and the single motion per name

\[
p\longmapsto Z+R(\lambda i)(R(\beta_i)p-Z)
-\mathrm{1}_{i<m}\lambda^2\mu\gamma i^2u .
\]

\textbf{Final choice of scale.} On $[-12W,12W]$ at the top and $[-4W/5,4W/5]$ below, protect the ideal crossings by disjoint closed intervals strictly inside $(-W/4,W/4)$ avoiding all finite knots. All crossings are there by the locations of $a$, $c$ and the calls.

The opposite outward directions give opposite signs. The ratio of the two radii gives $\eta _{-} = \eta _{+}/4$. Choose $\lambda$ last, small enough to apply \S\S{}7.2--7.4 to the fixed drawings and the protected intervals. All comparisons on the closed complementary pieces have positive margins. In the overlap where the lower graph is clipped, both families impose the same strict order.

For rational data, use the precision estimates in Appendix A and the ordering in Appendix B. The choice of scale in A.5 allows rounding of the master supports and of the direct motions while preserving the two open sides at each crossing.

Sample between successive outward exits above a common interior vertical section, reversing the physical direction at the lower pole. Every prefix gives a strict witness. The origin and a far point supply full and empty. First-half reversal makes the boundary graph connected. Its $2^{n}-2$ proper crossings have degree four after suppressing bends. Euler gives $2^{n}$ faces including the exterior, hence exactly one connected face per strict pattern.

\pdfbookmark[1]{8. Counting the sides of the master}{sec269}
\sect{8. Counting the sides of the master}

There are $O(n)$ reference and unassigned constraints. At each site every cell needs at most one baseline piece plus the extra pieces of its drawing. Each gap uses at most four pieces. This contributes O(nW) before the internal bends of the drawings. Intersection with the other half-planes can only decrease the count of distinct sides supplied by this list.

Each run of $m$ stored cells in the repeated part of one chart uses all the role profiles once. By Lemma $3$ the cost is at most $m+D_{m}$. The number of full calls in the two halves together is at most $2^{p}2^{\ell } = 2^{n-m}$. Hence

\[
 L_++L_-\le 2^{n-m}+2(m-1),\qquad
 W=O(2^{n-m}+n).
\]

Across both ends of both charts there are $4(m-1)$ partial calls. Even charging a whole drawing again for the missing rows in each costs only $O(m(m+2^{m}))$ pieces.

The exceptional cells contain the adjustment paths, the unused parts of the two completions in each half and the intervening outer slides, including those at the cuts. There are only $O(m)$ such $b$-name paths and associated slides per half. Each path has fewer than $2^{b}$ swaps and each slide fewer than $n$. Charge a drop per swap in these drawings. Their total cost, including initial lines, is $O(n(2^{b}+n))$. Each exceptional row is stored exactly once, even though the shifted copies of its graph appear elsewhere.

Consequently the side count is bounded by

\[
 \frac{2^{n-m}+2(m-1)}{m}(m+D_m)
 +O\!\left(nW+m(m+2^m)+n(2^b+n)\right). \tag{11}
\]

The additive error is $o(2^{n}/n^{3/2})$. In particular $2^{b} = 2^{n-p} \le 64 \cdot 2^{n}/n^{9}$, and $m/n \to 1/2$. The only leading term in (11), after normalization, is bounded by

\[
 \left(\frac nm\right)^{3/2}\frac{\sqrt m\,D_m}{2^m}.
\]

By (4) its limit superior is at most $8C_{0} = 8\sqrt{28/(3\pi )}$. Equation (1) gives the positive lower constant. This proves the theorem for asymptotic order. All sufficiently large integers $n$ are covered, with no divisibility restriction on $n$ itself. Existence for the remaining finite cases is already in [2].

\textbf{Consequence.} Constraining all copies to be directly congruent preserves the order of the best possible maximum side count when shapes can differ. Multiplication by $n$ also gives the sharp order $2^{n}/\sqrt{n}$ for the total in the congruent case. No claim about a best leading constant is required for either conclusion.

\subh{8.1. Counting the supplied supports}

Let $s = n-m+1$ be the number of assigned sites, $P$ the odd site count of \S{}7, $S_\sigma$ the total number of pieces in the $m$ profiles for chart $\sigma$, and $E_{\sigma ,u}$ the positive swap counts in the two exceptional cells of that chart. Use four gap pieces and one piece per row per exceptional swap as in A.4. Counting supplied half-planes with multiplicity before clipping gives

\[
\begin{aligned}
N={}&16P+4(P-s)+2s(10W+1)\\
 &+\sum_{\sigma=\pm}\left[
 (L_\sigma/m+m-1)(S_\sigma-m)
 +n\sum_{u}(E_{\sigma,u}-1)\right].
\end{aligned}
\]

The first terms count retained directions, unused sites, and one piece per cell plus four per gap. Each stored cell serves $m$ calls and incurs its bends once. Each role appears $L_\sigma /m$ times on the shared site. Role $r$ is missing at $r$ left stages and $m-1-r$ right stages, for $m-1$ temporary copies. A row of an exception is stored once despite its displaced occurrences. An empty exception would require just its baseline piece. Every genuine side uses a supplied line, so $K(n) \le N$ for this construction.

Use the bounds review with (11). For precision the exception term becomes $O(n^{2}(2^{b}+n))$, still negligible since $p \ge 9 \log _{2} n-6$. The other errors remain lower order. In Appendix B mark the surviving suffix and the second chain when $l > k$ and $c > 0$. Their passive descents attach to adjacent grids. Charge each internal slide to its following grid, including stationary occurrences. With cutoff $r = \operatorname{floor}((\log _{2} n)/4)$, the joint survival and short-endpoint estimate in B.3 gives the extra cost $O(rN_{a}N_{d} + E_{a}L_{d} + L_{a}E_d) = o(2^{m}/\sqrt{m})$ in that appendix's notation. Higher joins, initial rows and exceptional heights are covered by A.3--A.4. Thus

\[
\limsup \frac{\sqrt m\max_\sigma S_\sigma}{2^m}\le\sqrt2\,C_0,\qquad
L_++L_-\le 2^{n-m}+2(m-1).
\]

The two chart lengths have already been added. Since $m/n$ tends to $1/2$, the remaining multiplier is $2^{3/2}$, giving $4C_{0}$.

\pdfbookmark[1]{9. Reproducible checks and scope}{sec288}
\sect{9. Reproducible checks and scope}

Appendix C gives a standalone script, \texttt{verify.mjs}. It computes the integer certificate of \S1.1, checks the cut and the role assignments of both halves for $67\le n\le512$, and solves the finite counting relaxation below. The assignment check covers 892 halves and 183,344 partial stages. It checks 12,792,264 active assignments and the same number of missing roles. These finite checks concern the schedule and counting estimates. The proof for general $n$, including the transfer to convex polygons, is mathematical.

\subh{Bounds for small diagrams}

Set $T_n=0$ and work backwards, taking the least nonnegative integer $T_a$ that satisfies $T_a\ge T_{a+1}$ and (1a) for every $b>a$. The required bound is nondecreasing in each later tail, so this procedure minimizes $T_1$. Differencing the tails gives feasible corner counts for these constraints. The resulting minima give necessary bounds for polygons. Geometric attainability is a separate question.

\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ & Minimum total in relaxation & Lower bound per copy\\
\midrule
7 & 25 & 4 \\
8 & 44 & 6 \\
10 & 154 & 16 \\
12 & 543 & 46 \\
14 & 2,006 & 144 \\
16 & 7,465 & 467 \\
20 & 106,302 & 5,316 \\
24 & 1,543,562 & 64,316 \\
32 & 338,352,306 & 10,573,510 \\
\bottomrule
\end{tabular}\end{center}

\subh{Relation to earlier work}

The band argument and the two-chain path recursion build on [1], which obtains $K(n)<87\cdot 2^n/\sqrt n$ and matching orders when shapes may differ. The use of opposite drawings with controlled unused arcs builds on [2], whose Theorem B gives an all-$n$ construction with rational data and $2^{n-1}+8n-1$ sides.

Carroll, Ruskey and Weston [3, Theorem 2.3 and \S4] give the lower bound $\lceil(2^n-2-n)/(n(n-2))\rceil$ for $n\ge3$ and a seven-quadrilateral example related by rotations. Griggs, Killian and Savage [4, Theorems 3--4 and \S5] establish rotational symmetry for prime sizes in their setting. Here simplicity, convexity and direct congruence are required simultaneously.

The contributions in the construction are the completion of a prescribed partial path with three extra names, the two finite end schedules, the constant number of paths for endpoint adjustment, the overlapping shifts of one stored row, and the quadratic translation that isolates the exceptional drawings. Together these give the matching upper order. The smaller separator count, paired cost and normal approximation refine the constants.

\pdfbookmark[1]{Appendix A. Linear bit length is sufficient}{sec316}
\sect{Appendix A. Linear bit length is sufficient}

\textbf{Refinement.} The upper estimate for lim sup $A_{n}$ can be achieved with $O(n)$ bits for each rational numerator and denominator of the common vertices, rotation matrices and translations. There are strict witnesses of the same precision. The order of this bit bound is optimal for an explicit list of rational vertices. Bit length here is per scalar. The total size of the vertex list is exponential.

The qualitative argument in \S\S{}1--8 does not need this appendix. To retain the numerical coefficient as well as the order, we combine two ways of drawing paths. The first saves pieces. The second bounds the loss of precision through the recursion.

\subh{A.1. Integer levels for short sequences}

Suppose $q$ rows make $h$ drops. There is a drawing on $[0$, $1]$ with at most $q+h$ pieces, heights and slopes of absolute value at most $1$, and $O((h+1) \log (q+h+2))$ bits per vertex coordinate.

Give each row a new occurrence whenever it drops. Order all $N = q+h$ occurrences in a single list as follows. Start with the initial rows. At a drop retire the old occurrence but leave it in the list. Insert the new occurrence into the gap prescribed by the new order among the live occurrences. This is possible because all other live names keep their order. Use distinct integer levels from $N$ down to $1$ in the resulting list. Every state then has strictly ordered ideal levels. Each new occurrence is below the previous occurrence of the same name, because a passed name separates them.

Let $B$ be a power of two between $16(N+1)$ and $32(N+1)$. Start at the assigned levels with provisional slopes zero. For drop $j$ spend time $B^{-j}$, taking the moving row to its new level and continuing passive lines. A row travels less than $1/4$ from its assigned level while passive. Indeed a move of magnitude at most $N+1$ followed by passive continuation for the entire remaining time would give drift at most $(N+1)/(B-1)$. This proves the bound inductively. Each move is downward by at least $3/4$. Its slope is smaller than every preceding slope, by the ratio of successive durations. The drop argument of \S{}3.3 applies.

Rescale the whole nonempty time interval to $[0$, $1]$ by dividing time by its total duration, without any extra continuation. Divide heights by $4(N+1)B^{h}$ to bound slopes and values. The stationary case is immediate. Before rescaling, velocities are integers since the level at step $j$ has denominator dividing $B^{j-1}$ before the move. This follows inductively from the durations. All coordinates have the asserted bit size.

\pdfbookmark[1]{A.2. Joining drawings with bounded slopes}{sec324}
\sect{A.2. Joining drawings with bounded slopes}

The expanded path tree in \S{}3 has binary joins from $T$ and from the nontrivial split of A. Unary passages require no change. A binary join on $q$ names is two child paths with a single slide of length $q-1$ between them. A child can omit at most two names, which are fixed outside the moving block. This description is also true for inverted pieces.

Put the two child drawings, each normalized on $[0$, $1]$ with absolute heights and slopes at most $1$, on the first and last thirds of $[0$, $1]$. Include any omitted names at constant levels $2$ above or $-2$ below. The only case of two omissions has one at each end. Interpolate each row linearly across the middle third. Its only crossings are those of the slide, in order, since all passive rows keep their strict relative order.

The provisional graphs have absolute slopes at most $12$. Divide their heights by $128$ and add to every row

\[
 \frac12\min(t,1/3,1-t).
\]

At each join the common slope drops by $1/2$, more than the possible upward jump. The resulting rows are concave and again have heights and slopes of absolute value at most $1$. The operation adds at most $q+4$ pieces to the child totals. It does not change any comparison at a given time.

For a terminal two-chain grid, a direct drawing uses $c+d$ straight pieces in all. With $N = (c+1)(d+1)$ give the rows of $C$ and $D$ the respective heights

\[
 \frac{(c+1-i)(d+1)}{4N}-\frac t2
 \quad(1\le i\le c),\qquad
 -\frac{j}{4N}\quad(1\le j\le d).
\]

The pairwise times are distinct, all crossings are proper, and the two internal chain orders persist. At each rank the count from $C$ still decreases one at a time. Thus this traversal can replace a grid with the same endpoints. Interchange the chains for its inverse. Empty chains are allowed.

\subh{Precision through the tree}

The total depth is $O(n)$ because a bounded number of joins lowers an odd recursion budget by at least two, and substitution adds only one further such recursion. A vertex followed up the tree has time repeatedly transformed by $t \mapsto t/3$ or $(t+2)/3$. Its height is repeatedly divided by $128$ and augmented by an affine function of that time on the relevant third. If the original coordinates have a common denominator $D$, after depth $s$ their denominators divide $D \cdot 384^{s}$ up to a fixed factor. At a new bridge endpoint use the adjacent child value. Thus $O(n)$ bits at the initial drawings suffice throughout.

\pdfbookmark[1]{A.3. Keeping the leading coefficient}{sec335}
\sect{A.3. Keeping the leading coefficient}

Use the construction of \S{}3.3. Stop the \textbf{inner} recursion $R(d,0)$ with second-chain parameter $c$ whenever its free budget $k$ first falls at or below

\[
 r=\lfloor(\log_2 n)/4\rfloor .
\]

These stopped nodes have $r-3 \le k \le r$. If $c$ and the current first length $l$ are at most $n^{2/3}$, draw the entire stopped subtree by A.1, using exactly the drop decomposition charged in Lemma $3$. It has at most $2^{k}$ terminal grids by the normalized count. Its active size $q = k+l+c$ bounds both the cost of any grid in drops and the length of every slide inside it. Hence the number of drops is $O(2^{k} q) = O(n^{11/12})$. The required bit size is $O(n)$. Use A.2 for all other joins and all remaining grids.

\subh{How many extra pieces are charged?}

At budget $k$ within the inner recursion, an occurrence of $R(k,l)$ carries walk probability $2^{k-d}$, counting the six branches separately and excluding killed walks. A budget is visited at most once on a branch. Thus the number of occurrences at this budget is at most $2^{d-k}$. For $k \le d/2$ it is $O(2^{d-k}/\sqrt{n})$ because such a visit requires survival of at least $\lfloor d/8\rfloor$ trials. The reflection estimate of \S{}3.2 applies to this deterministic trial count, conditioning on its $binomial$ number of signed steps.

There are $N_{a} = O(2^{a}/\sqrt{n})$ outer occurrences. In either walk the chance of ever reaching height above $n^{2/3}$ is exponentially small in $n^{1/3}$. Indeed there are at most $n$ trials. For any fixed time the independent signed or zero increments have moment generating function at most $\exp (t^{2}/2)$ per trial at argument $t$. The exponential Markov bound, optimized at $t = n^{-1/3}$, followed by a union bound gives at most $n \exp (-n^{1/3}/2)$. Ignoring killing only increases this bound.

At budget $1$ or $3$ distribute the surviving probability equally over the $2^{k}$ base grids. A terminal outer occurrence with $c > n^{2/3}$ has probability at least $2^{-a}$ per leaf. The total number of such occurrences is bounded by $2^{a}$ times that small probability. For each inner budget, occurrences with $l > n^{2/3}$ are similarly bounded by $2^{d-k}$ times the probability. The total cost from all these exceptions, even charging each an entire remaining subtree of $O(n2^{k})$ pieces at inner budget $k$, is $o(2^{m}/\sqrt{m})$. The same bound holds if each exceptional outer leaf is charged its full inner tree of $O(n2^{d})$ pieces.

\pdfbookmark[1]{A.4. From the tree to rational charts}{sec343}
\sect{A.4. From the tree to rational charts}

All outer joins except the substituted grids cost $O(n2^{a})$ pieces. Inner budgets above $d/2$ cost at most $O(n^{2} 2^{a+d/2})$ pieces by the occurrence bound. In the remaining nonexceptional range, each visit costs $O(k+n^{2/3})$ extra pieces, either for a bounded number of joins between the recursive children or for the initial rows of an A.1 drawing. The total extra cost there is at most a constant times

\[
 \frac{2^a}{\sqrt n}\sum_{k=r-3}^{\lfloor d/2\rfloor}
 \frac{2^{d-k}}{\sqrt n}(k+n^{2/3})
 =O(2^m n^{-7/12})=o(2^m/\sqrt m).
\]

The root join and the second traversal with opposite orientations obey the same estimates. The nonextra pieces in the stopped subtrees are charged to the drops already counted in Lemma $3$. Thus (4) as a limiting upper estimate for the number of drawing pieces survives. A fixed affine rescaling puts the drawing strictly inside the required height range.

\subh{The rest of the chart data}

In the two exceptional cells per half a cheaper precision argument suffices. If a drawing has $s$ swaps, at times $j = 0$, $\ldots$, $s$ use heights $-2j^{2}$ minus the current rank. Interpolate and rescale. The common slope decrease dominates rank increments of magnitude at most $1$. Only the exchanged pair changes order per step. A stationary path uses constant heights. This costs $O(n(s+1))$ pieces. The factor $n$ added to the exceptional term in (11) is harmless by $p \ge 9 \log _{2} n-6$.

All times, heights and line coefficients so far use $O(n)$ bits. Every nonzero number formed from a bounded number of such rationals by field operations has magnitude between $2^{-O(n)}$ and $2^{O(n)}$. This applies uniformly, regardless of the number of comparisons. In particular a prescribed crossing can be bracketed by rational times with this precision and made strictly interior to its two pieces. The other comparisons and the changes of order at the bracket ends have margins at least $2^{-O(n)}$. Use the finitely many affine endpoints and intersection times to see this.

Choose $\eta _{+}$ dyadic of size $2^{-O(n)}$ sufficiently small for \S{}6.1. Then $\gamma = \eta _{+} R_{+}$ gives $\eta _{-} = \eta _{+}/4$. Choose $\tau$ and finally $\mu$ dyadic in the same manner. For interpolated levels between existing rows use equal subdivisions of gaps, or integer offsets beyond the extreme rows. The baseline, shifts, cuts and all gap data use only $O(n)$ bits. Every scaled graph line and crossing comparison in the limit is rational of this precision.

\pdfbookmark[1]{A.5. Uniform control of the physical scale}{sec351}
\sect{A.5. Uniform control of the physical scale}

This part makes the choice of a small motion quantitative. In the estimates write $E$ for a positive bound $2^{O(n)}$ independent of $\lambda$. Its constant may increase a fixed number of times. All estimates below hold for sufficiently small $\lambda \le 2^{-C_{1}n}$ with an absolute $C_{1}$. At the end take $\lambda = 2^{-C_{2}n}$ with one sufficiently large integer $C_{2}$. Products of a fixed number of bounds $E$ are still of this form.

At unassigned sites use the two slopes $\pm W$ with zero intercept in \textbf{both} charts. The extreme slopes are therefore the same everywhere. Round the physical half-plane coefficients of the master to dyadics using an absolute error at most $\lambda ^{4}$. Approximate each final direct motion to this accuracy in its matrix and translation entries, retaining a rational unit rotation. The half-angle parameter can be chosen of absolute value at most $1$ by factoring off a half-turn when needed. Dyadic approximation and the unit-circle formula use $O(n)$ bits. A uniform disk remains inside, and the bodies stay inside a fixed disk, say radius $3$, since the retained reference normals have gaps at most $2\delta$.

\subh{The central strip}

While analyzing an active inequality, undo only the small motion and compare its current coefficients to their limiting reference values. On the radius-three disk the errors from the limiting inequality are at most $\lambda E$, including the original changes of supports. A tight inequality of limiting normal $u(\theta )$ for a reference side therefore puts the point within $\lambda E$ of that side segment. Indeed its normal coordinate is $1+O(\lambda E)$, and the neighboring constraints bound the tangential coordinate by the usual two half-gap tangents up to $O(\lambda E/\sin \delta )$. The same calculation for a cap of limiting height $H$ bounds its tangential coordinate in absolute value by $\lambda E$, using the two incident normals. Factors polynomial in $n$ are absorbed into $E$.

In $|X| < \delta /10$ only the top site, or the bottom site and its two incident sides, can therefore be active. All other limiting side portions and lower vertices have $|X| > \delta /3$ by the angular gaps. In $|x| \le 2W$ in the top chart and $|x| \le 4W/5$ in the lower chart, (9) and the Taylor estimates give errors at most $\lambda E$ in graph slopes and intercepts compared to (5). The coefficient errors contribute at most $\lambda ^{4} E/\lambda ^{2}$. The denominator for solving for height, after the chart scaling is factored out, tends uniformly to $1$. Even after allowing the full scaled horizontal range the height errors are at most $\lambda E$.

\pdfbookmark[1]{A.6. Preserving the comparisons after rounding}{sec357}
\sect{A.6. Preserving the comparisons after rounding}

Remove repeated identical graph lines at a site. On the crossing neighborhoods of A.4, the two crossing lines have positive slack to all other supporting lines of their respective graphs. Shrink the neighborhoods using their rational endpoints and knots if needed. All the required nonzero slacks, slope differences and endpoint comparisons are at least $1/E$. Off those neighborhoods the finite pairwise order margins have the same bound, by taking the union of the rational piece endpoints for each pair. Taking lower envelopes does not enlarge the uniform height error. Hence $\lambda E$ errors preserve the crossings and exclude further ones there.

At $x = \pm 2W$ the terminal lines of the top graphs are uniquely exposed, with strictly extreme slopes. The limiting slopes for different positions differ by at least $1$ and the order gaps grow toward the corresponding infinity. This persists after rounding. For the lower chart the old-side difference of \S{}7.2 has error at most $\lambda ^{2}E$ on the clipping range, with leading factor $\lambda R_{-}\tan \delta$. The old sides have slopes in physical coordinates larger in magnitude than all cap slopes. Thus the inner program, the clipping comparisons and the takeover of the incident sides persist. Beyond the clipping range the relevant incident normal has the strict sign of (10), with magnitude at least a constant times $\delta$.

\subh{Uniform comparison away from the strip}

At $|X| \ge \delta /10$ the proximity estimate of A.5 fixes the side of the vertical axis of every limiting active side or vertex, except for the horizontal top side where (10) directly gives $-X$. All possible velocities have a common sign and magnitude at least $c\delta$ for some absolute $c > 0$, by the strict inequalities in \S{}7.3.

For a possible contact $p$ choose the copy $i$ with greater outward velocity, and one of its tight inequalities. Write $N$ for its limiting normal and $e(\theta )$ for the corresponding clockwise tangent. Before the small motion, in the frame after the site rotation, every added inequality has normal $N-\lambda q e(\theta )$ with $|q| \le W$. Its offset is common to first order up to $\lambda ^{2}E$. In copy $j$ choose the corresponding extreme $q' = \pm W$ maximizing $-q' p \cdot e(\theta )$. For an old side simply use the identical old side. Expanding the inverse motions, the other signed violation is at least

\[
 0+\lambda(i-j)V(p,\theta)-\lambda^2E>0 .
\]

Here the initial zero is the chosen tight inequality. The selection of $q'$ makes the extra first-order tangential term nonnegative, and the rounding errors fit within the remainder. This rules out contact. The same argument on the chosen incident side works beyond the lower clipping range inside the strip.

\pdfbookmark[1]{A.7. Rational vertices and witnesses}{sec365}
\sect{A.7. Rational vertices and witnesses}

Only a fixed number of products, powers and sums of the uniform bounds entered the smallness conditions on $\lambda$. Taking $C_{2}$ large enough in A.5 meets them simultaneously, for example by making every final $\lambda E$ smaller than the required inverse exponential margins. The argument uses maxima over finitely many lines, without accumulating an error once per line.

The retained supporting half-planes now have rational coefficients with $O(n)$ bits each. Every actual master vertex is the intersection of two nonparallel lines of this list. Its coordinates have $O(n)$ bits by the two-by-two determinant formula. The same is true for image vertices and all actual crossing points, using the rational motions. The half-plane count still gives the side bound, since changing the coefficients adds no constraint.

In either chart the physical abscissas of the intended crossing points are distinct within that chart. Choose a rational physical abscissa between successive crossings by averaging. For the initial and final orders a small rational displacement of the first or last abscissa toward the exterior of the program suffices. The crossings lie well within the graph-dominated part. The vertical exits there are on lines with rational coefficients of $O(n)$ bits. Taking intermediate heights between consecutive exits provides all proper strict witnesses with $O(n)$ bits per coordinate. The origin and a fixed far point cover the remaining two.

\subh{A matching precision obstruction}

If every numerator and denominator of a rational point has at most $s$ binary digits, there are at most $2^{4s+2}$ choices of such planar points, allowing signs. A convex polygon with $K$ maximal sides has $K$ distinct genuine vertices. The lower bound in \S{}1 therefore implies

\[
 4s+2\ge\log_2 K\ge n-\tfrac32\log_2 n-O(1).
\]

In particular the maximum per-entry bit length in an explicit rational vertex list is necessarily $\Omega (n)$. Together with the preceding construction, the order is $\Theta (n)$. This statement concerns rational coordinate lists, with separate numerators and denominators. It makes no lower claim for symbolic descriptions of the polygon.

\subh{Separation of claims}

The side-order theorem uses only \S\S{}1--8. A.1--A.4 keep the same leading upper estimate when short drawings are composed with controlled precision. A.5--A.7 realize this estimate by exact rational data of linear bit length.

\pdfbookmark[1]{Appendix B. Halving the upper coefficient}{sec375}
\sect{Appendix B. Halving the upper coefficient}

The drawing cost in Lemma $3$ allows one new drop for every single step in a rise. Most of these crossings can be included in existing drops. We prove

\[
 \limsup_{n\to\infty}\frac{n^{3/2}K(n)}{2^n}
 \ \le\ 4 C_0=4\sqrt{\frac{28}{3\pi}}\simeq 6.89451 .
\]

The refinement keeps the rational precision of Appendix A. It changes only the way a complete rotating template is drawn. The common master, placement counts and all join conditions are as in the main proof.

\subh{B.1. Commuting independent swaps}

In the history of one name, record only its own swaps, each as upward or downward. A downward run is a maximal consecutive string of downward moves in this history. Swaps between other names are ignored. Sum the numbers of downward runs over all names.

\textbf{Lemma $5$.} Any finite word of adjacent swaps can be reordered to use exactly that many drops, preserving its endpoints and the sequence of distinct successive prefix sets at every rank.

\textbf{Proof.} Allow the interchange of two consecutive swaps at ranks differing by at least two. Their position pairs are disjoint. Each changes just its own prefix rank, with the same new set in either ordering. Each name's own history is unchanged, including the identities of its successive partners.

Take the lexicographically largest rank word obtainable by these interchanges. Suppose a name moves down at rank $j$ and next moves down again, necessarily at rank $j+1$. While that name waits at position $j+1$, every intervening swap has rank at most $j-1$ or at least $j+2$.

If there is a rank at least $j+2$ in this intervening interval, the first such swap commutes back past its predecessors there and past the original $j$. This increases the word. Otherwise the next $j+1$ commutes back past all intervening swaps of ranks at most $j-1$. If any intervening swaps existed, this too would increase the word. Thus the two downward moves are consecutive.

It follows that every downward run is already a single drop. Two runs cannot combine in one drop, since every such drop has a single moving name with no upward step. This proves the lemma.

\subh{A small example}

Take two chains $C$, $D$ of lengths $c$, $d$ and a free name $x$. In the inverse of the one-name extension we start at $CDx$, interchange the chains, raise $x$ and interchange the chains again. Instead, exchange $C$ with Dx and then $D$ with $xC$,

\[
 CDx\longrightarrow DxC\longrightarrow xCD.
\]

These enlarged grids use at most $c+d$ drops in total. As each member of $C$ descends past $D$ it continues past $x$. Each member of $D$ descends past $x$ just before continuing past $C$. Within each name's history the crossings occur in the original order.

\pdfbookmark[1]{B.2. The charge inside a short subtree}{sec390}
\sect{B.2. The charge inside a short subtree}

Use the stopped inner recursions in A.3, with $r = \lfloor (\log _{2} n)/4\rfloor$. Consider a stopped occurrence of $R(k,l)$, with second chain of length $c$ supplied by the outer recursion. Its free budget satisfies $r-3 \le k \le r$. Use either traversal, with the opposite grids already chosen in barred pieces. Let $g$ denote the number of terminal grids in this occurrence, including stationary ones.

In the expanded word, a single slide separates each pair of consecutive grids. There is no initial or final slide. This follows by induction from the binary joins and the unary passages of \S{}3. Thus there are $g-1$ joining slides, including any of zero length. The word is drawn as a single unit under A.1 after applying Lemma $5$. For subtrees above the height threshold of A.3 use the bounded-slope joins of A.2 instead, with the separate error charge of A.3.

\subh{Permanent members of the two chains}

First suppose $l > k$ and $c > 0$. Mark all members of the second chain and all except the first $k$ members of the first chain. Both marked groups are nonempty. They persist on their respective chains in every terminal grid, and no marked name is the moving name of a joining slide.

To see this, follow a branch of the two-chain recursion. The $T$ joins hold a free name outside their child paths. In the split of A a free name is prefixed to the first chain in one child, or its first member is held outside the other child. The moving name in that split is the free name $x$. No child changes the membership of the second chain. Each change of first-chain length by one consumes at least one unit of free budget along a branch. Thus at most $k$ first members can be removed. Inversion leaves these statements true on the same named subpaths.

Every grid swaps the marked groups as blocks relative to one another. No joining slide exchanges two marked members. Therefore each marked name alternates between descending and ascending grids. In each grid it makes at least one move, all in that grid's direction for that name.

A slide between consecutive grids can move a marked name downward only as a passive participant in a rise. That move belongs to the downward run in one of the two adjoining grids, because exactly one of them moves that name downward. This accounts for all such moves, even if both neighboring slides attach to the same run.

\subh{Counting runs}

Write $u_F$ for the number of names in the descending chain of grid $F$ in the chosen traversal. Each grid contributes at most $u_F$ downward runs before joining slides are counted. At most $2k$ names are unmarked. They contribute at most $2k$ additional downward runs per slide, since each passive name moves once and a moving name that descends makes only one run. Hence an upper bound on the number of drops from Lemma $5$ is

\[
 \sum_F u_F+(2k+1)(g-1). \tag{12}
\]

For $l \le k$ or $c = 0$, use the crude bound $k+l+c$ per slide in place of $2k+1$. We next show that these exceptions have negligible cost.

\pdfbookmark[1]{B.3. Summing the charges}{sec402}
\sect{B.3. Summing the charges}

For $s = a$ or $d$ let $E_{s}$ count terminal grids of $R(s,0)$ whose original first-chain length is at most $2r$. We claim $E_{s} = o(2^{s}/\sqrt{n})$. In the walk of \S{}3.2 each surviving terminal grid carries probability $2^{-s}$ after the final base multiplicities are split equally. The number $J$ of signed steps is at least a fixed positive fraction of $s$ except with probability $O(1/s)$, by the same Chebyshev estimate.

Given $J = j$, the probability of survival and final height $h \ge 0$ is zero at the wrong parity. Otherwise, writing $v = (j-h)/2$, reflection gives

\[
 2^{-j}\left(\binom jv-\binom j{v-1}\right)
 = 2^{-j}\binom jv\frac{h+1}{j-v+1}.
\]

For $j$ of order $s$ this is $O((h+1)s^{-3/2})$ by Stirling's bound. Summing to $2r$ gives $E_{s}/2^{s} = O(1/s+(r+1)^{2}s^{-3/2}) = o(n^{-1/2})$.

\subh{All slide costs are lower order}

Pair each joining slide inside a stopped subtree with the following terminal grid. For either traversal of the full rotating path the grid dimension pairs $(c$, $h)$, in original order of the two recursion levels, form two copies of the Cartesian product of the outer and inner leaf lists. The internal first length $l$ differs from $h$ by at most $k$. Thus a slide costs $O(r)$ beyond the grid charges in (12), except that we can pay up to $c+h+2r$ when $c = 0$ or $h \le 2r$.

Summing these bounds, the extra slide cost is at most

\[
 O\big(rN_aN_d+E_a L_d+L_a E_d\big)=o(2^m/\sqrt m).
\]

Here $L_{s} = 2^{s}-N_{s}$ and $N_{s} = O(2^{s}/\sqrt{n})$ by (2) and (3). All the charges for joins above the stopped subtrees, their initial rows, and heights above $n^{2/3}$ are already lower order by A.3 and A.4. Lemma $5$ never increases the number of drops. Thus A.1 still uses $O(n)$ bits. One may expand all inversions before drawing each stopped occurrence, joining the prescribed traversals by A.2.

\subh{The remaining grid cost}

The two orientations together in one rotating path charge at most $c+h$ for each matched grid pair. The resulting number $S_{m}$ of straight pieces in either template satisfies

\[
 S_m\le L_aN_d+N_aL_d+o(2^m/\sqrt m),
 \qquad \limsup\frac{\sqrt m\,S_m}{2^m}\le \sqrt2\,C_0 .
\]

Indeed $a$, $d \sim m/2$ and $m = 1+a+d$. Replacing $m+D_{m}$ in (11) by $S_{m}$ multiplies this last coefficient by $2^{3/2}$. This proves the refined estimate. As specified in \S{}4.4, use the same reordered profiles for every full and partial call in a half, including all temporary roles. Rebuild the separator paths, framed ends and exceptional words from the corresponding fragments, with the closing rise in the last exception.

\clearpage
\pdfbookmark[1]{References and publication notes}{refs}
\sect{References}
\textbf{[1]} Joshua Wicoff. \href{https://joshuawicoff.com/venn-side-counts/}{\emph{Side counts for simple Venn diagrams of convex polygons}}. Open Inquiry, preprint v1.0, 2026.

\textbf{[2]} Joshua Wicoff. \href{https://joshuawicoff.com/congruent-venn/}{\emph{Simple Venn diagrams from congruent convex curves and polygons}}. Open Inquiry, preprint v1, 2026.

\textbf{[3]} Jeremy Carroll, Frank Ruskey and Mark Weston. \href{https://arxiv.org/abs/cs/0512001}{\emph{Which $n$-Venn diagrams can be drawn with convex $k$-gons?}} arXiv:cs/0512001.

\textbf{[4]} Jerrold Griggs, Charles E. Killian and Carla D. Savage. \href{https://doi.org/10.37236/1755}{\emph{Venn diagrams and symmetric chain decompositions in the Boolean lattice}}. Electronic Journal of Combinatorics. DOI 10.37236/1755.

\subh{Materials and disclosure}
Appendix C contains the complete verification script. Text and figures are licensed under CC BY 4.0. Code is licensed under MIT.

Joshua Wicoff directed the research and publication. OpenAI GPT models developed the proofs, wrote and ran the computations, reviewed sources and drafted the text. Review was internal and AI-assisted. This preprint has had no independent human verification or external peer review.

\pdfbookmark[1]{Appendix C. Verification script}{supplement}
\sect{Appendix C. Verification script}
Save the listing as \texttt{verify.mjs} and run \texttt{node verify.mjs} with Node.js 20 or later. The source contains the literal listing between the two verbatim delimiters. No packages or network access are required. In the output, \texttt{assign} counts partial stages, \texttt{checks} counts occupied roles and \texttt{miss} counts temporary assignments. The final test uses integers scaled by $2^{72}$.

\subh{Reading the output}
The backward calculation reports the three columns in the table in \S9. The count of odd values of $t_0$ is 223, counting once per diagram before the split between halves. The last output gives the two grid indices of the final improvement, the scaled numerator, the denominator and a lower bound scaled by $10^{20}$ and rounded down. Every comparison with an expected output is an assertion.

The script does not generate the polygons. In particular the exact integer checks for $67\le n\le512$ test the finite schedules at the two ends. Extending the construction to all sufficiently large sizes and controlling the unassigned arcs use the arguments in the text.

\clearpage
\subh{Listing 1. Integer checks for the bounds and the two partial ends}
\begingroup
\fontsize{8.4}{11.6}\selectfont
\begin{verbatim}
// The sharp order for congruent polygonal Venn diagrams
// Joshua Wicoff, 2026. MIT license. Run with node verify.mjs.
// Exact integer tail calculation using (1a), monotonically backwards.
import assert from 'node:assert/strict'
function relaxation(n) {
  const x = [1n], T = Array(n+1).fill(0n)
  for(let j=1;j<=n;j++) x[j]=x[j-1]*BigInt(n-j+1)/BigInt(j)
  x[0]=x[n]=0n
  for(let a=n-1;a>0;a--) {
    T[a]=T[a+1]
    let s=0n
    for(let b=a+1;b<=n;b++) {
      s+=x[b-1]+T[b]
      const d=BigInt(b-a), t=(s+d-1n)/d-x[a-1]-x[b]
      if(t>T[a]) T[a]=t
    }
  }
  return [Number(T[1]),Number((T[1]+BigInt(n-1))/BigInt(n))]
}
const rows = [[7,25,4],[8,44,6],[10,154,16],[12,543,46],[14,2006,144],
              [16,7465,467],[20,106302,5316],
              [24,1543562,64316],[32,338352306,10573510]]
for(const [n,total,perCopy] of rows) assert.deepEqual(relaxation(n),[total,perCopy])
console.log('Band relaxation, n / total / per copy', rows)

// Section 4.4. Track the cut, endpoints and all temporary assignments.
// Determine m by comparing (2^m n^5)^2 <= 2^n without floating point.
const roles = ()=>{
let cases=0,odd=0,assign=0,checks=0,miss=0
for(let n=67;n<=512;n++){
 let m=3; while((1n<<BigInt(2*(m+2)))*BigInt(n)**10n <= (1n<<BigInt(n)))m+=2
 let e=(m-2).toString(2).length, b=4*Math.ceil((2*m+2+e)/4),p=n-b
 if(m<3||p<1)throw Error("range")
 let turns=1n<<BigInt(p), t=2n*turns/3n, cut=t+(t&1n)
 let scale=1n<<BigInt(b-m), M=BigInt(m)
 if((t^(t>>1n))!==turns-1n)throw Error("Gray")
 odd+=Number(t%2n)
 for(let [idx,H] of [cut,turns-cut].entries()){
  let ok=0,L
  for(let j=10;j<10+2*m;j+=2){
   let J=H-2n-BigInt(j)
   if(J>0n&&J*scale%M===1n){ok++;L=J*scale+M-1n}
  }
  if(ok!==1||L%M)throw Error("length")
  let tmp=new Array(m).fill(0)
  for(let j=1;j<m;j++)for(let right=0;right<2;right++){
   let time=j-1, used=new Set(), labels=[]
   for(let role=0;role<m;role++){
    let r=idx===0?m-1-role:role
    let i=(time-r+m)%m
    let active=right?i>=j:i<j
    if(active){
     if((right?r<j:r>=j)||used.has(i))throw Error("role")
     used.add(i);labels.push(i);checks++
    }else{tmp[r]++;miss++}
   }
   if(idx)labels.reverse()
   if(labels.some((q,k)=>q!==k+(right?j:0)))throw Error("order")
   assign++
  }
  if(tmp.some(v=>v!==m-1))throw Error("cost")
  cases++
 }
}
return {cases,odd,assign,checks,miss}
}
const stats=roles()
console.log('End assignments', stats)
assert.deepEqual(stats,{"cases":892,"odd":223,"assign":183344,
                        "checks":12792264,"miss":12792264})

// Section 1.1. Cubic and quartic series followed by outward squaring.
// All divisions that are used as floors have nonnegative numerators.
// The index v selects one admissible test, with no optimality requirement.
const certificate = ()=>{
const H=131072n, D=1n<<72n, up=[], lo=[], P=[]
let area=0n, S=0n, A=0n, v=2n*H, last
for(let i=0n;i<=4n*H;i++){
  const u=i*i, F=2n*H*H*(1n<<14n), G=24n*F**4n
  const p=G-24n*u*F**3n+12n*u*u*F*F-4n*u**3n*F
  let a=D*p/G, b=(D*(p+u**4n)+G-1n)/G
  for(let j=0;j<14;j++){
    a=(a*a)>>72n
    b=(b*b+D-1n)>>72n
  }
  lo.push(a); up.push(b)
  if(i)area+=lo[i-1n]+a
  P.push((6n*H*H*area-i*D)/(12n*H**3n))
}
for(let i=H;i<=4n*H;i++){
  while(v<3n*H && (i+v)*up[v]*(H*H+v*(i+v))>H*H*(H*(P[i]+P[v])+A)) v++
  const trial=(H*(P[i]+P[v])+A)/(i+v)-up[i]-up[v]
  if(trial>S){ S=trial; last=[Number(i),Number(v)] }
  A+=S
}
if(79788452n**2n*355n>=226n*10n**16n || S*79788452n<=42344n*1000n*D)
  throw Error("lower bound failed")
return [last,S.toString(),D.toString(),(S*79788452n*10n**12n/D).toString()]
}
const result=certificate()
console.log('Last increase, S, D, floor(10^20 times certified bound)', result)
assert.deepEqual(result,[[473940,342911],"2506180037506836365262",
                         "4722366482869645213696","42344071844347825775"])
console.log('All checks passed.')
\end{verbatim}
\endgroup
\end{document}